\documentclass[11pt]{article}
\usepackage[letterpaper,textwidth=6.15in,textheight=8.7in,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks,pdfauthor={Shiwei Chen},
 pdftitle={Sharp Information-Moment Thresholds for Finitary Bernoulli Isomorphisms}]{hyperref}
\numberwithin{equation}{section}
\newtheorem{mainthm}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{corollary}[lemma]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[lemma]{Example}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\ind}{\mathbf 1}
\newcommand{\fwd}{R_{\to}}
\newcommand{\rev}{R_{\gets}}
\newcommand{\Bern}{\mathsf B}
\newcommand{\Bin}{\operatorname{Bin}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{\nolinkurl{arXiv:#1}}}
\title{\bfseries Sharp Information-Moment Thresholds for\\ Finitary Bernoulli Isomorphisms}
\author{Shiwei Chen\\[3pt]
 \small Nanjing Tech University, Nanjing 211816, China\\
 \small\href{mailto:zabc@njtech.edu.cn}{\texttt{zabc@njtech.edu.cn}}
 \quad\small ORCID \href{https://orcid.org/0009-0001-2523-700X}{0009-0001-2523-700X}}
\date{December 19, 2026}

\begin{document}
\maketitle
\begin{abstract}
For each integer $k\ge3$ we construct two finite Bernoulli bases whose
information moments first differ at order $k$ and a single finitary
isomorphism of their shifts on $\Z$ with finite moments of every order
below one for both coding radii. This answers a question of Harvey and
Peres in the negative. Finite mean in the forward direction alone forces
permutation of the bases for an isomorphism. For an equal-entropy factor
it gives a pressure inequality excluding any odd first discrepancy.
At order three we prove a logarithmic lower bound on the truncated
mean, even for factors. At orders at least four our examples admit
division of the radius by a single logarithm times any power above
three of the iterated logarithm. At orders at least ten the two tails
can be simultaneously $o(1/n)$ along a subsequence.
\end{abstract}

\textit{License.} MIT.
\normalsize

\section{The question and the thresholds}\label{sec:main}
Write $\Bern(p)$ for the shift on $A^\Z$ with law $p^\Z$, where $p$
is a strictly positive probability vector on a finite alphabet $A$.
For $X_0\sim p$ put
\[
 I_p(a)=-\log_2 p_a,\qquad M_j(p)=\E I_p(X_0)^j,\qquad H(p)=M_1(p).
\]
Information is measured in bits. Unsubscripted logarithms are natural.
We say that the \emph{first discrepancy} is $k$ if $M_j(p)=M_j(q)$
for $0\le j<k$ and $M_k(p)\ne M_k(q)$.

A factor $\phi$ commutes with the shift and sends the source law to
the target law, modulo null sets. Its coding radius $R$ at zero is the
least $r\ge0$ for which the input word on $[-r,r]$ forces the output
letter, in the sense of essential constancy on that cylinder. The
factor is finitary if $R<\infty$ almost surely. A finitary isomorphism
has a finitary inverse. Denote the two radii by $\fwd,\rev$, with
expectations under the corresponding source laws. There are countably
many cylinders and translates, so the forced values hold pointwise
on a common invariant conull set. For a fixed $r$, forcing and the
forced value are functions of the word alone.

Harvey and Peres \cite[\S7 of the preprint]{HP} ask whether, for
equal-entropy bases and an integer $k>2$, a finitary factor with
$\E R^{1-1/k}<\infty$ forces equality of the $k$th raw log-probability
moments. These moments differ from $M_k$ by a common nonzero factor.
The question assumes neither invertibility nor equality of the
intermediate moments. The following examples have both properties.

\begin{mainthm}[Power thresholds]\label{thm:A}
For every integer $k\ge3$ there are finite positive bases $p,q$ with
first discrepancy $k$ and one finitary isomorphism
$\Bern(p)\to\Bern(q)$ such that, for either radius $R$,
\begin{equation}\label{eq:signed}
 \Prob(R>t)\le C_0\frac{\log^{63}(2+t)}{1+t},\qquad
 \E\frac{R}{\log^C(2+R)}<\infty\quad(C>64).
\end{equation}
In particular $\E\fwd^s+\E\rev^s<\infty$ for every $0<s<1$.
Among isomorphisms the least power forcing equality at order $k$
given equality in all lower orders is
\[
 s_*(2)=1/2,\qquad s_*(k)=1\quad(k\ge3),
\]
whether one charges both radii or just the forward radius. Among
equal-entropy factors the same values hold for $k=2$ and for odd
$k\ge3$. For even $k\ge4$ no power $s<1$ suffices for factors.
\end{mainthm}

Here a power $s$ forces equality if for all pairs satisfying the
lower-order hypotheses and every map in the specified class, finiteness
of the charged $s$-moments implies $M_k(p)=M_k(q)$. The bases in
Theorem~\ref{thm:A} depend on $k$. The exponent in the question is
$2/3$ at order three and $3/4$ at order four.

\begin{mainthm}[Finite mean in one direction]\label{thm:B}
Let $\phi:\Bern(p)\to\Bern(q)$ be an equal-entropy finitary factor
with $\E R<\infty$. Then
\begin{equation}\label{eq:pressure}
 P_p(t):=\sum_a p_a^t\ \le\ \sum_b q_b^t=:P_q(t)\qquad(t\in\R).
\end{equation}
In particular the first discrepancy cannot be odd. If $\phi$ is a
finitary isomorphism, the probability vectors agree up to permutation.
\end{mainthm}

\begin{mainthm}[A third-order lower bound]\label{thm:C}
For any finitary factor with first discrepancy three, for all
sufficiently large $t$,
\begin{equation}\label{eq:third}
 \E(R\wedge t)\ge c\log t,\qquad
 \Prob(R>t)\ge c\frac{\log\log t}{t\log t}.
\end{equation}
The constants can be chosen using only $p,q$. If $W$ is positive,
nondecreasing and slowly varying at infinity and
$\sum_{j\ge1}1/W(2^j)=\infty$, then $\E[R/W(2+R)]=\infty$.
In particular $\E[R/\log(2+R)]=\infty$.
\end{mainthm}

\begin{mainthm}[Higher-order examples]\label{thm:D}
For each integer $k\ge4$ there exist finite positive bases with first
discrepancy $k$ and a single finitary isomorphism for which, in either
direction,
\begin{equation}\label{eq:gauge}
 \E\Psi_\varepsilon(R)<\infty,\qquad
 \Psi_\varepsilon(x)=
 \frac{x}{\log(2+x)\,[\log\log(e^e+x)]^{3+\varepsilon}}
 \quad(\varepsilon>0).
\end{equation}
Thus every denominator $\log^C(2+R)$ with $C>1$ suffices for that map.
For every $k\ge10$ one can also arrange
\begin{equation}\label{eq:gaps}
 \liminf_{n\to\infty}n\big(\Prob(\fwd>n)+\Prob(\rev>n)\big)=0.
\end{equation}
\end{mainthm}

Thus a pointwise lower bound $c/n$ at every large scale cannot hold
in general. The bare logarithmic denominator remains open in
Theorem~\ref{thm:D}.

\subsection{Reading the thresholds}
The table lists the least forcing exponents, including the endpoints.
The final column charges only the factor map.
\begin{center}
\small
\begin{tabular}{@{}lccc@{}}
\toprule
 & \multicolumn{2}{c}{Finitary isomorphism} & Equal-entropy\\
 \cmidrule(lr){2-3}
 Order & Both radii & Forward radius & finitary factor\\
\midrule
 $2$ & $1/2$ & $1/2$ & $1/2$\\
 Odd $k\ge3$ & $1$ & $1$ & $1$\\
 Even $k\ge4$ & $1$ & $1$ & Open at $1$, fails below $1$\\
\bottomrule
\end{tabular}
\end{center}
An equal-entropy factor need not be invertible. For fair binary input,
$Y_i=X_i+X_{i+1}\pmod 2$ has iid fair output since every $n$-word
has two $(n+1)$-word preimages. Complementation exchanges its two
lifts and preserves the input measure.

\subsection{Context and organization}
Keane and Smorodinsky \cite{KS} proved qualitative finitary
isomorphism at equal entropy. Parry \cite{Parry} gave an information
obstruction under finite expected coding lengths, and Schmidt
\cite{Sch84} obtained rigidity for Bernoulli bases with two finite
means. We use Schmidt's later hyperbolic invariant \cite{Sch87}
to pass from one finite mean to rigidity. With a strict entropy drop,
Serafin \cite{Serafin} obtained finite expectation and Harvey, Holroyd,
Peres and Romik \cite{HHPR} obtained exponential tails.

Harvey and Peres \cite[Theorems 1 and 2]{HP} proved the half-moment
variance obstruction and, for each preassigned power below one, gave
nonpermutation examples with that moment finite in both directions.
In their family the order of moment agreement varies with the
parameter. Here we fix the first unequal order and reach all subunit
powers at once. Gabor \cite{Gabor24} obtained all powers below $1/2$
for general equal-entropy finite aperiodic Markov pairs. His subsequent
work \cite{Gabor25} proves a $d/2$ variance obstruction and rigidity
under exponential tails for factors on $\Z^d$. We use his periodic-word
comparison in Section~\ref{sec:ring}.

Other forms of finitary coding include the renewal and Markov
constructions of Angel and Spinka \cite{AS} and Spinka \cite{Spinka},
and the entropy-efficient codings and countable-alphabet isomorphism
theorem of Meyerovitch and Spinka \cite{MS}. Constraints on the map
can have quite different origins, as in Soo's coordinatewise monotone
binary isomorphism \cite{Soo} and the gradient factors of Ray and
Spinka \cite{RS}. Our concern is the radius at a prescribed first
discrepancy for iid laws on the line.

Sections~\ref{sec:mean} and \ref{sec:ring} prove the obstructions.
Sections~\ref{sec:device} and \ref{sec:resources} develop finite
bijections shared by the examples. The main difficulty is to supply
large uniform sets while allowing most sites of each set to certify
locally that they are unchanged. In Sections~\ref{sec:signed}
and \ref{sec:read} opposite signs cancel before drawing fresh resources.
Sections~\ref{sec:unsigned} and \ref{sec:sparecost} instead use the
additional vanishing moment to leave a spare at each scale.
Section~\ref{sec:extensions} gives extensions with explicit restrictions.

The key quantitative choice is how to leave a small discrepancy
after a match. At each step we add a common random rank to a pair
of rank laws. Most points can then be paired at a fixed sum.
The difference left over is an exact convolution. A smooth cutoff
lets each vanishing moment reduce its size, while a small reserve
keeps the old ranks well distributed near the edge. By arranging
that different routes to a level give the very same residual laws,
we can cancel there even when earlier choices were different.
A second ingredient is a deterministic bound on how much any
later operation can change an earlier rank. It lets an individual
bit rule out all possible changes by inspecting a short part of
a random walk.

\section{One integrable direction}\label{sec:mean}
Let $Y=\phi(X)$ and use $I_p(X_I)$ for the sum of letter
informations over $I$. For $I=[1,n]$, let $D_I$ count positions in
$I$ whose largest centered window inside $I$ fails to force the
output. Write $u(r)=\Prob(R>r)$ and $A(t)=\E(R\wedge t)$. Then
\begin{align}
 \E D_I &\le 2\sum_{r=0}^{n-1}u(r)=2A(n),\label{eq:erasures}\\
 H(X_I\mid Y_I)=H(Y_I\mid X_I)&\le 2A(n)\log_2|B|,\label{eq:entropy}\\
 \E|I_q(Y_I)-I_p(X_I)|&\le 4 M A(n),\qquad M=\max_b I_q(b).
 \label{eq:information}
\end{align}
Indeed, the erased set is known given $X_I$, with at most $|B|^{D_I}$
possible completions, and the two block entropies agree. The input
cylinder is contained modulo null sets in the event specifying all
forced letters. By the product law, their total information cannot
exceed $I_p(X_I)$. The positive part of the difference in
\eqref{eq:information} is therefore bounded by $M D_I$, and the
difference has mean zero.

\subsection{The half moment}
For completeness, if $\E\sqrt R<\infty$ then $A(n)/\sqrt n\to0$
by dominated convergence with majorant $\sqrt R$.
By \eqref{eq:information} the two centered block sums divided by
$\sqrt n$ have the same limiting law. The iid central limit theorem
gives equal variances, including the degenerate case. This recovers
the one-dimensional obstruction of \cite{HP}.

For sharpness use Meshalkin's example as described in \cite[\S3]{HP}. A fair sign marks
a donor with two independent payload bits or a recipient with none.
Keep the sign and give each site one bit, sending the second donor
bit to the matching recipient. Regard donors as opening and recipients
as closing parentheses. An opening pairs at the first return to zero
of the sum starting there with steps $+1,-1$. Read backwards for a
closing. The first-return rule gives mutually inverse matches by
strict positivity between the two cuts. By reflection, after the
first step the chance of remaining positive for $m$ more steps is
$2^{-m}\binom{m}{\lfloor m/2\rfloor}=O((1+m)^{-1/2})$. Thus every site
is paired almost surely. Conditional on signs this is a permutation
of independent bits, inverted by the same pairing, with all radius
moments below $1/2$ finite. Information has source lengths 1 and 3
with equal probabilities and constant target length 2. The second
moments are 5 and 4.

\subsection{The asymptotic relations}
Suppose now $\E R<\infty$, and put $C=2\E R\log_2|B|$. We first prove
the isomorphism assertion of Theorem~\ref{thm:B}. Write
$X^-=X_{(-\infty,0]}$ and similarly for $Y^-$. By
\eqref{eq:entropy}, conditioning on all of $Y^-$ and exhausting by
finite suffixes gives $H(X^-\mid Y^-)\le C$. In particular the
conditional law is purely atomic almost surely. The information
of the realized suffix under that law increases to minus the logarithm
of the mass of the realized half, with expectation bounded by $C$.

Invertibility and stationarity imply
\begin{equation}\label{eq:halves}
 H(X_{(-\infty,-m]}\mid Y^-)=
 H(X^-\mid Y_{(-\infty,m]})\longrightarrow 0.
\end{equation}
Indeed choose a finite suffix $S$ with
$H(X^-\mid S,Y^-)<\epsilon$ by the chain rule. Its own conditional
entropy given $Y_{(-\infty,m]}$ tends to zero by martingale convergence,
since all of $Y$ determines $S$. The residual term stays below
$\epsilon$ upon further conditioning.

Draw two independent pasts given $Y^-$. The probability of any
disagreement through $-m$ is at most the left side of
\eqref{eq:halves}, since $1-\sum p_i^2\le-\sum p_i\log_2 p_i$ for
any discrete law. The decreasing events thus have null intersection.
For almost every $Y^-$, \emph{every} pair of its positive-mass atoms
agrees sufficiently far to the left, as each pair has positive
conditional probability. Restrict the graph to realizations where the
conditional law has this property and the actual half is an atom.
Intersect with the corresponding sets for right halves, all translates,
and both directions. The exchanged argument uses the same
\eqref{eq:entropy}, with $Y$ determined by $X$. On this invariant
conull graph eventual agreement toward either end is preserved in
both directions for all pairs.

We use the following classical input from Schmidt
\cite[Corollary 5.2]{Sch87}. A finitary isomorphism of irreducible
finite Markov shifts preserving the two asymptotic relations in both
directions preserves the Perron root of the entrywise $t$-powered
transition matrix as a function of $t$. Here all rows of the source
matrix are $p$, so this root is $P_p(t)$, and likewise for $q$.
Equality determines the largest probability by taking $t$th roots as
$t\to\infty$, then its multiplicity by division by its $t$th power
and passage to the limit. Subtract and repeat. This proves permutation
without a bound on the inverse radius.

\subsection{Pressure for a factor}
We no longer assume invertibility. By \eqref{eq:entropy}, exhaustion
after conditioning on all of $Y$ gives $H(X\mid Y)\le C$. As above,
the conditional measures are atomic. Equivariance of disintegration
follows from uniqueness and stationarity, simultaneously for all
shifts. The conditional mass of the actual input is therefore a
positive shift-invariant random variable, hence constant by ergodicity.
Disintegration once more gives the same mass to every positive atom
on almost every fiber. Thus each such fiber has exactly $D$ atoms of
mass $1/D$, with $D$ a fixed positive integer. We use the conull
graph of these atoms. They can be indexed measurably by ordering
successive letters in a fixed enumeration of $\Z$, taking the first
positive conditional cylinder at each step and removing each atom
once chosen. All maps may be taken Borel on conull sets.

Fix $I=[1,n]$ and $J=[1-m,n+m]$. Choose $m$ independent of $n$ so
$2\sum_{d>m}u(d-1)<1/4$. Outside $J$ force outputs using the windows
of radius $d-1$ at distance $d$ from $I$. Simultaneous success is
a condition on the exterior of $I$ of probability at least $3/4$.
For almost every successful exterior all input words $w$ on $I$
belong to the graph and give the same exterior output off $J$.
This simultaneous assertion uses positivity and finiteness of the
word list. Write $v(w)$ for the resulting $J$-word. Its multiplicity
is at most $D$.

For almost every such exterior, simultaneously for all pairs,
\begin{equation}\label{eq:ratio}
 \frac{p^I(w')}{p^I(w)}
 =\frac{q^J(v(w'))}{q^J(v(w))},
\end{equation}
where superscripts denote product probabilities. To prove this, fix
two words and partition the successful exteriors by their two
$J$-words and two fiber indices. On any positive piece, appending
$w$ and then replacing it by $w'$ changes the input measure by
the left ratio.
Each resulting input set maps injectively onto its image by the fixed
index, with image measure $D$ times its input measure by disintegration.
These images are measurable by the indexed sections. They correspond
exactly by replacement of one fixed $J$-word by the other, giving
the right ratio by the product law. Discard the finitely many null
pieces. This argument allows a noninjective factor.

By \eqref{eq:information} the expectation of
$|I_p(X_I)-I_q(Y_J)|$ is at most $4M\E R+2mM$. Markov's inequality
gives a successful exterior and a realized word with this absolute
difference bounded by a constant independent of $n$. By
\eqref{eq:ratio}, on that exterior $q^J(v(w))=c_n p^I(w)$ for
every $w$, with $c_n$ bounded above and away from zero uniformly.
For each fixed real $t$ all summands are positive, so
\[
 c_n^t P_p(t)^n=\sum_w q^J(v(w))^t\le D P_q(t)^{n+2m}.
\]
Taking $n$th roots proves \eqref{eq:pressure}. At 1 the nonnegative
analytic difference $P_q-P_p$ vanishes, and its $j$th derivative there
is $(-\log 2)^j(M_j(q)-M_j(p))$. A first nonzero derivative must have
even order. This completes Theorem~\ref{thm:B}. Applying the inequality
twice also gives the two-integrable-radii conclusion directly.

\begin{example}[The inequality by itself]\label{ex:even}
For any even $k\ge4$, give lengths $L+i$, $0\le i\le k$, masses
\[
 m_i^\pm=w_i\pm 2^{-L}(-1)^i\binom{k}{i},
\]
where the $w_i$ are positive dyadic rationals summing to one and $L$
is large enough for positivity and integrality of $2^Lw_i$.
Take $2^{L+i}m_i^\pm$ atoms of probability $2^{-L-i}$.
With $p$ the minus law and $q$ the plus law, for $z=2^{1-t}$ one has
$P_q(t)-P_p(t)=2^{1-L}z^L(1-z)^k\ge0$.
Its zero at 1 in the variable $t$ has order exactly $k$. Thus even
with all lower moments equal the pressure inequality alone gives no
even-order equality. No finite-mean factor is asserted for these laws.
\end{example}

\section{The third moment on a ring}\label{sec:ring}
We prove Theorem~\ref{thm:C}. Assume $H(p)=H(q)=H$, with common
variance $\sigma^2$ and unequal third moments. We retain $A,u,M$
from Section~\ref{sec:mean}. For $a=p,q$ write
$\phi_a(\xi)=\E\exp(i\xi(I_a-H))$ and $\mu_a=\E(I_a-H)^3$.
The logarithm near zero is
$-\sigma^2\xi^2/2-i\mu_a\xi^3/6+O(\xi^4)$, by boundedness.
In particular, writing $\xi=N^{-1/2}$,
\begin{equation}\label{eq:char}
 \sqrt N\,|\phi_p(\xi)^N-\phi_q(\xi)^N|
 \longrightarrow e^{-\sigma^2/2}|\mu_p-\mu_q|/6>0 .
\end{equation}

\subsection{Forcing and cutting}
On a ring of $N$ independent source letters take $0\le r<N/2$.
Let $Z_i^{(r)}$ be the target information forced by the circular
$r$-window at $i$, set to zero on erasure. Its erasure indicator
$H_i^{(r)}$ has mean $u(r)$. For larger admissible radii any previously
forced value is unchanged. For every ring word $x$,
\[
 \sum_i I_p(x_i)\ \ge\ \sum_i Z_i^{(r)}.
\]
Indeed repeat the word $m$ times in a line cylinder. Its probability
is at most that of the forced outputs in the $m-2$ interior periods.
Take negative logarithms, divide by $m$ and pass to the limit as in
the periodic comparison of \cite[\S2]{Gabor25}. This uses no value
of the code on an exceptional periodic sequence. Coupling each single
window to the line and using equal entropy bounds the mean of this
nonnegative difference by $MN u(r)$. Consequently
\begin{equation}\label{eq:ringforce}
 \left|\phi_p(\xi)^N-
 \E\exp\left(i\xi\sum_i(Z_i^{(r)}-H)\right)\right|
 \le M\sqrt N\,u(r).
\end{equation}

For any set of sites omitting a consecutive gap of length at least
$2r$, cut in that gap with $r$ unused sites on either side of the cut.
Extend the resulting input by independent letters. This couples all
selected windows at once to the line, where the true informations $X_i$
are iid with the target law and
$|X_i-Z_i^{(r)}|\le M H_i^{(r)}$ on the selected sites.
Different terms below may use different cuts. There is a genuine issue
for the whole ring. For example, successive binary differences modulo
two of fair bits have iid proper marginals on the ring but even total
parity. The following expansion controls the term involving every block.

\subsection{Removing the full interaction}
Fix a large integer $D$. If $A(2^D)>D$ the desired lower bound at
that scale already holds. Otherwise let $N=2^d$ for
$\lceil D/2\rceil\le d\le D$. For any consecutive block $B$ write
\[
 z_B(X)=\exp\left(i\xi\sum_{i\in B}(X_i-H)\right),
 \qquad b_B(X)=z_B(X)-1 .
\]
Compare expectations of $b_{\rm ring}$ for $Z^{(N/4)}$ and for the
iid target. Successive steps have $m=1,2,4,\ldots,N/2$ equal parents
of length $\ell=N/m$. The expression entering a step is the
difference of expectations of $\prod_B b_B$ over the parents. The
incoming ring radius is $N/4$ at the first step and $\ell/2$ thereafter.

Reduce that radius to $r=\lfloor\ell/4\rfloor$. Split each parent
into halves $B_1,B_2$ and use
\[
 b_B=b_{B_1}+b_{B_2}+b_{B_1}b_{B_2}.
\]
All but the product of all children omit an interval of length at
least $2r$, so can be compared by the line coupling. Carry the full
product to the next step. At $\ell=2$ the new radius is zero and
even this last product can be compared on the line.

We bound both the reduction error and the coupled errors. Telescope
each product one factor at a time. A changed factor in parent $B$
costs at most $M\xi\sum_{i\in B}H_i^{(r)}$ by consistency or coupling.
Each other parent contributes at least one factor. Exclude $B$ and
its circular neighbors and greedily select mutually nonadjacent
parents, deleting at most three per choice. This gives at least
\[
 h_m=\max(0,\lfloor m/3\rfloor-2)
\]
parents. In each keep one factor on a block $C$ equal to that parent
$B'$ or one of its children. In all intermediate products the
factor is bounded in modulus by the local random variable
\begin{equation}\label{eq:proxy}
 |b_C(Z^{(r)})|+M\xi\sum_{i\in B'}H_i^{(r)} .
\end{equation}
The expanded parent intervals are disjoint, so these bounds are
independent of one another and of the changed parent's erasure count.
No independence of the coupled true outputs from that count is needed.

For $m\ge2$ we may couple $C$ alone. Its true centered sum has
mean absolute value at most $\sigma\sqrt{\ell}$. Hence the expectation
in \eqref{eq:proxy} is at most
$C_0(\sqrt\ell+\ell u(r))/\sqrt N$. If $\ell\ge D^2$, use
$(r+1)u(r)\le A(2^D)\le D$ to get $O(m^{-1/2})$.
For $\ell<D^2$, the deterministic bound $O(\ell/\sqrt N)$ is
$O(m^{-1/4})$, since $\ell^3\le D^6\le N$ eventually.
Bound the remaining factors by two. There are at most $3^m$ expanded
terms and one radius reduction. The sum of the charged parent lengths
in a telescoping sum is at most $2N$ since there are at most two
children per parent. Thus the cost of the step is bounded by
\begin{equation}\label{eq:step}
 c_m\sqrt N\,u(\lfloor N/(4m)\rfloor),\qquad
 c_m=C_1^m m^{-h_m/4},\qquad \sum_{m\ge1}m c_m<\infty.
\end{equation}
Enlarge $C_1$ to include \eqref{eq:ringforce} at $m=1$.

By \eqref{eq:char} and \eqref{eq:step}, uniformly over the indicated $d$,
\[
 c\le \sum_{j=0}^{d-1}c_{2^j}2^d u(\lfloor 2^{d-j-2}\rfloor).
\]
For fixed $j$, the sum over $d$ without $c_{2^j}$ is at most
$C2^j A(2^D)$. Indeed for $a=d-j-2\ge1$ use
$2^a u(2^a)\le2\sum_{s=2^{a-1}}^{2^a-1}u(s)$ and charge $a=-1,0$
to $u(0)$. Summing first over $d$ proves $A(2^D)\ge c'D$.
Monotonicity extends the bound to all large $t$.

The dyadic upper sum for $A$ gives
$\sum_{j=0}^D 2^ju(2^j)\ge c''D-O(1)$. Set $a_j=1/W(2^{j+2})$.
Partial summation against the decreasing $a_j$ yields divergence of
$\sum_j a_j2^ju(2^j)$, since the partial sums dominate a positive
multiple of $\sum_{j\le D}a_j$ up to a constant. Slow variation
means $W(cx)/W(x)\to1$ for each $c>0$. Thus
$a_j/a_{j+1}\le\sqrt2$ eventually. Summing backwards from the last
$j$ with $2^j<R$ gives
$\sum_{2^j<R}2^ja_j\le C R/W(2+R)$, using monotonicity and adjusting
the constant for bounded $R$. Taking expectations proves divergence.

\subsection{A bound at each scale}
Take large integer $t$, $m=\lceil K\log t/\log\log t\rceil$ and
$N=2tm$. We may assume $u(t)\le1/t$. Use \eqref{eq:ringforce} at
$r=t$ and blocks of length $2t$. With $z_j=z_{B_j}$, expand
\[
 \prod_{j=1}^m z_j
 =\prod_{j=1}^m(z_j-1)+
 \sum_{a=1}^m\prod_{j<a}(z_j-1)\prod_{j>a}z_j .
\]
Each summand omits a whole block. In its telescoping comparison
choose separated parents just among the first $a-1$ blocks, excluding
the changed block and its neighbors. Formula \eqref{eq:proxy} now has
expectation $O(m^{-1/2})$ by $tu(t)\le1$. The other uncentered factors
have modulus one. The error is at most
\[
 C\sqrt N\,u(t)\,2^a(C_2/\sqrt m)^{\max(0,\lfloor(a-1)/3\rfloor-2)}.
\]
The multipliers of $\sqrt N\,u(t)$ sum to a bounded quantity by
grouping $a$ in threes. The full product of centered factors has
expectation bounded in modulus on each side by
$2^m(C_2/\sqrt m)^{\lfloor m/3\rfloor}$, using separated blocks on
the ring and independence for the iid target. Its logarithmic bound
is $-(m/6)\log m+O(m+\log m)$, so for fixed $K>6$ this is
$o(N^{-1/2})$ in the original scale. By \eqref{eq:char} and
\eqref{eq:ringforce}, $Nu(t)\ge c$. This proves the second assertion
of \eqref{eq:third}, with real $t$ following by rounding. The proof
of Theorem~\ref{thm:C} is complete.

\section{A reversible operation on finite sets}\label{sec:device}
The examples separate a symbol into a point of a finite uniform set
and a string of independent fair bits, called its payload. A point of
integer rank $x$ carries $x$ bits plus a fixed offset. To rearrange
the payloads it suffices to conserve the sum of ranks at the end of
each finite operation.

\begin{example}[An earlier parity code]\label{ex:small}
A small illustration of the role of a sign uses the bases
\[
 (1/2,1/8,12\times1/32),\qquad (1/2,6\times1/16,8\times1/64).
\]
Their common first and second moments are $11/4,11$ and the third
moments are $203/4,103/2$. Copy the common half-mass symbol.
Conditional on the other alternative take a uniform triple of even
parity at the source, of odd parity at the target, with one payload
bit per one. This gives exactly the displayed multiplicities. Keep
the first bit as a sign. Two opposite signs can exchange their
two-bit suffixes, changing both parities and conserving the total
number of ones. Like signs with distinct suffixes can exchange the
first differing bit. Equal suffixes can be kept together for a later
decision, since replacing both by the same new suffix preserves
the equality test. These are local rules from a different construction.
We use the example only to illustrate cancellation. The estimates
below concern larger bases.
\end{example}

\subsection{Live sets and columns}
Let $U_a$ be uniform on the integers in $[-a,a]$. A live point is
one awaiting its final image. Two ordered sets of the same size $M$
have rank laws $P,Q$ on $[-a,a]$, so a point consists of a rank $x$
and an index among its $MP(x)$ or $MQ(x)$ copies. Either set may be
the input. Conditional on a common record the point is uniform in
its set. All data in the following operation are rational except
for constants in estimates.

Supply a uniform neutral rank $t\in[-b,b]$ and an independent uniform
index in $\{1,\ldots,J\}$. Write $s=x+t$. Fix a new width $a'$,
$a+a'\le b\le 2a'$, a reserve $0<\theta<1/2$, and a function
$0\le c(t)\le1$ supported on $|t|\le a'-a$. Put
$\lambda=\sum_t c(t)/(2b+1)$. Assume $P,Q\ge\theta U_a$.
On the $P$ side allocate the following masses to a retry and to the
remaining column, respectively, with the same formulas for $Q$:
\begin{align}
 F_P(x,t)&=\frac{(1-c(t))(P(x)-\theta U_a(x))}{2b+1},
 \label{eq:retry}\\
 W_P(x,s)&=\frac{c(s-x)P(x)+(1-c(s-x))\theta U_a(x)}{2b+1}
 \ind_{\{|s-x|\le b\}} .\label{eq:col}
\end{align}
The retry keeps $t$ in its record. Its probability is
$p_F=(1-\lambda)(1-\theta)$ and its new rank law is
$(P-\theta U_a)/(1-\theta)$. Write $V_P(s)=\sum_x W_P(x,s)$.
Suppose the desired promotion probability $0<p_G\le\theta/10$ and
new positive laws $P',Q'\le2U_{a'}$ satisfy
\begin{equation}\label{eq:balance}
 V_P-V_Q=\frac{c*(P-Q)}{2b+1}=p_G(P'-Q').
\end{equation}
Outside $[-a',a']$ the two remaining columns are identical. Inside,
each old rank is allowed and the mass on each side is at least
$\theta/(2b+1)$. Removing $p_G P'(s)$ and $p_G Q'(s)$ leaves equal
masses, at least $\theta/[2(2b+1)]$ there. These leftovers terminate
at fixed $s$. The promoted rank is $s$.

\begin{lemma}[Integer copies and displacement]\label{lem:device}
Choose common sizes $M_F,M_G$ clearing the denominators of the two
retry and the two promotion laws, respectively. The operation can
be realized by partitioning each side into equal terminal lists
and labeled copies of the specified live sets. The labels agree
in both directions. A single index suffices, of bit length bounded
by a constant times the sum of the bit lengths of the sizes,
widths, $1/\theta$ (as a rational), $p_G$ and one common denominator
for \eqref{eq:retry} on both sides, plus a constant.

Suppose also that $U_a/2\le P,Q\le2U_a$,
$|P-Q|\le(2D/a)U_a$, $D\ge1$, and $c$ has Lipschitz constant $L_c$
with $2a L_c\le\theta/2$. In a terminal pair the old ranks differ
by at most $C(1+D)$. In any promoted copy, for \emph{any} pair of
points on the two sides of new ranks $s,s'$, the old ranks satisfy
\begin{equation}\label{eq:back}
 |x-x'|\le C(1+D)+ C a L_c |s-s'|/\theta .
\end{equation}
On a retry the old rank is the new rank and $t$ stays fixed.
\end{lemma}
\begin{proof}
There are $M(2b+1)J$ equally likely points per side. Make the
counts in \eqref{eq:retry} integral, the count at each $t$ divisible
by $M_F$, and $N_G=M(2b+1)Jp_G$ a multiple of $M_G$ with
$l=N_G/M_G\ge2a+1$. Require at least $2a+1$ terminal points in
each middle column. For example take for $J$ the product of the
common retry denominator, $M_F M_G$, the denominator of $p_G$,
and $\lceil100(2a+1)(2b+1)/\theta\rceil$. Indeed the total retry
count at $t$ is the same on both sides. Partition it by old rank
into copies with the prescribed multiplicities and number these
copies. This gives the asserted index bound.

In each remaining column list points in increasing order of $x$,
breaking ties by a fixed order. From a list of size $N$ select
$K=N_G P'(s)$ points on the first side, and use $Q'$ on the other.
The number selected in the first $i$ positions is $\lfloor iK/N\rfloor$.
Pair the unselected lists in order at fixed $s$. Split the selected
list into $l$ consecutive equal sections. For a fixed section number,
taking that section across all columns yields one copy of the new
set, with exactly $M_G P'(s)$ points at rank $s$ on the first side.
Use the order inside the section for the index within rank. The
record on promotion consists of the section number, leaving the
whole new point free. Empty selections are skipped. All retry and
promotion copies are equally sized across the two sides for their
respective records.

For the displacement bound let $\nu_{P,s}=W_P(\cdot,s)/V_P(s)$ in
a middle column. Relative to $U_a/(2b+1)$ the weights are within
factors $1/2$ and 2 of $\theta+(1-\theta)c(s-x)$, which varies by
at most $\theta/2$ and is at least $\theta$. Thus
$\nu_{P,s},\nu_{Q,s}\ge c_0 U_a$ for an absolute $c_0>0$.
Replacing $P$ by $Q$ changes each weight by a relative $O(D/a)$.
Moving the sum from $s$ to $s'$ changes the weights in total
absolute value by at most $C L_c|s-s'|/(2b+1)$. Normalizing costs
at most twice the reciprocal lower mass bound. The cumulative
distributions of $\nu_{P,s},\nu_{Q,s'}$ therefore differ by at most
\[
 C\big(D/a+ L_c|s-s'|/\theta\big).
\]

For two laws on $m$ consecutive ranks with each mass at least $c_0/m$
and cumulative error $e$, quantiles with arguments at distance $h$
differ by at most $1+m(e+h)/c_0$. The mass strictly between their
ranks is at most $e+h$. Prefix rounding gives cumulative error at
most $1/K$ for the selected list and $1/(N-K)$ for its complement
relative to the full list. An argument in a sublist quantile interval
can be moved into the full interval for the same rank by at most
that error, by comparing both endpoints. The same section number
puts the two selected arguments within $1/l$, and each nonempty
selection has $K\ge l$. Thus the full arguments differ by at most
$3/l$. Complementary lists are paired at equal arguments with at
most $2/(2a+1)$ total rounding error in the middle. Outside the
middle $x$ is unchanged. These bounds give \eqref{eq:back} and the
terminal estimate. They use lower masses only for the full columns.
\end{proof}

\begin{example}[A complete integer transfer]\label{ex:columns}
To illustrate the counting rule take $a=1$, $a'=5$, $b=6$, $J=6$,
$M=12$, multiplicities $(5,2,5)$ and $(3,6,3)$, $\theta=1/4$
and $c(t)=\ind_{\{|t|\le3\}}$. This small step cutoff illustrates
the integer partition independently of the smooth estimates.
At each $|t|>3$ retain one point per rank and index for the columns.
The other points give six retry copies with counts $(4,1,4)$ or
$(2,5,2)$, hence 36 copies of size 9 overall. The table gives counts
per individual column, with $K$ the selection.
\[
\begin{array}{c|rrrrrrrr}
 |s|&0&1&2&3&4&5&6&7\\ \hline
 N_P&72&72&72&48&42&18&12&6\\
 N_Q&72&72&72&60&30&18&12&6\\
 K_P&12&12&12&6&18&12&0&0\\
 K_Q&12&12&12&18&6&12&0&0\\
 N_P-K_P=N_Q-K_Q&60&60&60&42&24&6&12&6
\end{array}
\]
Thus six promotion sections of size 22 give $p_G=132/936=11/78$,
and 480 terminal pairs remain. For example at $s=3$ one selects
every eighth point on the first side and positions $\lceil60i/18\rceil$
on the second. The section label survives an arbitrary later change
of the promoted point.
\end{example}

\subsection{Cancellation}
Two live sets with the same laws and opposite orientations can finish
together. On a fixed total rank $s$ pair the two ordered product lists
by increasing first rank $x$, breaking ties deterministically. They
have equal size by interchange of the factors. The two conditional
mass functions are proportional to $P(x)Q(s-x)$ and $Q(x)P(s-x)$.
Under the bounds of Lemma~\ref{lem:device}, both dominate a fixed
multiple of the uniform law on their common interval and have
relative difference $O(D/a)$. The quantile estimate gives displacement
$O(1+D)$ in either rank. No additional randomness is used.

\section{Supplying and reading finite sets}\label{sec:resources}

\subsection{Rows from a finite alphabet}
We first describe resources common to both constructions. Each
physical site has a copied fair active indicator. Active sites,
called rows, carry the primary points and a fixed finite number
of ordered slots. A slot has a fair neutral bit with one additional
fair payload bit when it is one, and an independent auxiliary bit.
Every site, including inactive sites, has a fixed finite number of
copied independent structural fair bits. These coordinates and the
primary data are independent given activity, except for the indicated
payload lengths. Conditional on an active origin, the numbers $L$ of
inactive sites immediately preceding successive rows, including the
origin's row, are iid with $\Prob(L=l)=2^{-l-1}$. All row estimates
use this law, often called the Palm law at an active site.

Here is how to obtain any fixed number $m$ of independent integer
heights with tails $2^{-t}$, $t\ge0$, in each row, together with
independent fair strings up to those lengths. Choose $b_0$ with
$m2^{-b_0}\le1/2$. The desired vector $v$ of heights has mass
$2^{-m-\sum v_i}$. Its degree $\sum_i\lfloor v_i/b_0\rfloor$ has
tail at $t\ge1$ at most $m^t2^{-b_0t}\le2^{-t}$, by a union over
weak compositions of $t$ (at most $m^t$). In increasing layers $L$,
fill the mass $2^{-L-1}$ from the remaining vector masses in order
of degree and then lexicographically. There is enough mass at
degrees at most $L$ by the tail bound, and no mass remains after
all layers. All pieces through layer $L$ have denominators dividing
$2^{b_0(L+m)}$. Conditional on $L$ this selection uses at most
$b_0(L+m)$ fair bits. Each height is at most $b_0(L+1)$, so separate
bits supply the strings. A fixed number of bits per site in the
preceding gap and its active endpoint suffices. The resulting row
marks have the stated joint law, although they can depend on the
physical gap. No infinite random tape is part of the base.

To give a slot one of countably many categories with target
probabilities $w_i>0$, suppose $2\sum_i\sqrt{w_i}<1$. Round each
$w_i$ upwards to $4^{-e_i}$ within a factor four. Since
$\sum_i2^{-e_i}\le1$, disjoint dyadic intervals of lengths $2^{-e_i}$
can be packed in decreasing length order, giving a prefix code.
Accept a word if its prefix occurs in the fair string of one sampled
height and the string is long enough. Its probability is exactly
$4^{-e_i}$. Otherwise the slot has blank category. This is a function
of a finite string, also on failure. For target counts $q_i$ per
row with $\sum_i\sqrt{q_i}<\infty$, use $m_*$ independent slots and
$w_i=q_i/m_*$ for a sufficiently large fixed $m_*$. Write $\bar q_i$
for the actual means. Dyadic start tests below use separate heights
or nested thresholds on a specified common height.

\subsection{Neutral ranks with few possible changes}
Suppose a step needs a uniform $t\in[-b,b]$ with guaranteed displacement
at most $h\le b$, $h$ a positive integer. A \emph{bundle} consists of
ordered disjoint lists of neutral bits called components. Its usable
uniform value, with the information identifying its set, will be
called a packet. Ignore all payloads while forming packets.

In each component take the Greene--Kleitman symmetric chains
\cite{GK}. Read a one as an opening and a zero as a closing
parenthesis, matching by a stack. After removal of pairs the unmatched
bits have the form $0^v1^{m-v}$. Keeping the pairs fixed, all $m+1$
cuts occur. Indeed the intervening matched strings are balanced
blocks, and the residual string makes no new match. Given the pair
label, $y=m-v$ is uniform on $0,\ldots,m$, and the number of ones is
$y$ plus the number of pairs. A unit step can flip only the last
unmatched zero or the first unmatched one.

Take the first $h$ components whose chains have at least $100b$
points, rejecting the bundle if there are too few. In their product
give $(y_1,\ldots,y_h)$ a successor by increasing coordinate
$1+(\sum y_i\bmod h)$ if possible. The only predecessor decreases
the coordinate for the previous residue. The rules are partial
inverses and the sum strictly increases, so the box splits into
paths. From the beginning of each path cut consecutive pieces of
$2b+1$ points, rejecting the final short remainder. Record the chain,
path and piece labels and all unused bits. On a full piece the position
$t=-b,\ldots,b$ is uniform and the number of ones is a label-dependent
constant plus $t$. Every $h$ successive moves visit each coordinate
once. A displacement at most $h$ therefore changes any component by
at most one step. The two candidate positions per selected component
are known from its original bits alone, in either direction.

For $n$ fair bits the number of unmatched bits is at least the absolute
walk sum $|S_n|$. Since $\E S_n^2=n$ and $\E S_n^4=3n^2-2n$,
Cauchy--Schwarz on $\{S_n^2\ge n/2\}$ gives probability at least
$1/12$ for that event. A component with at least $C b^2$ bits thus
has a sufficiently long chain with probability at least $1/12$ for
an absolute $C$. Given long chain labels the fraction of points
lacking $2b$ forward steps is at most
$h\lceil 2b/h\rceil/(100b)\le3/100$ by a union over coordinates.
This bounds the rejected fraction, since each point of a short
remainder lacks that many steps.

\begin{lemma}[Local exclusion]\label{lem:min}
On a consecutive observed part of a component, a possible flip is
incident to a minimum cut of the walk with steps $+1,-1$ for $1,0$.
For a prescribed cut with $u,v$ observed steps on its two sides the
probability of a minimum, conditional only on the list geometry
independent of the bits, is at most
\begin{equation}\label{eq:min}
 C(1+u)^{-1/2}(1+v)^{-1/2}.
\end{equation}
The expected number of minimum cuts on any such list is bounded
uniformly in its length.
\end{lemma}
\begin{proof}
The last unmatched zero attains the last strict record low and the
first surviving one leaves a global minimum. A minimum remains one
on restriction to an interval containing the cut. Reverse and negate
the steps on the left. The two walks must stay nonnegative, an event
of probability $2^{-u}\binom{u}{\lfloor u/2\rfloor}$ on the left by
reflection and similarly on the right. Independence and the central
binomial bound give \eqref{eq:min}. Sum over $u+v=n$, splitting at
$n/2$, for the uniform bound.
\end{proof}

In particular, suppose category slots have iid frequency $p$ and
component starts in their subsequence have independent probability
comparable to $b^{-2}$. A slot of that category looks both ways up to
distance $t$ in the slot line or the component boundaries, whichever
comes first. In one direction the available count is the minimum
of a binomial variable $B$ of mean $pt$ and an independent geometric
failure count $G$ before a start. On the left the present start mark
is tested first, on the right the next start is excluded. The two
counts are independent given membership. We have
\[
 \E(1+\min(B,G))^{-1/2}
 \le C\big((1+pt)^{-1/2}+b^{-1}\big).
\]
Indeed use the binomial lower tail for $B$, and for $G$ sum its masses
up to $b^2$ and bound the integrand thereafter by $1/b$. Testing both
adjacent cuts by \eqref{eq:min}, allowing a one-step shift, bounds
the joint probability of membership and failure to exclude a flip by
\begin{equation}\label{eq:twoends}
 C\big(\min(p,1/t)+p/b^2\big).
\end{equation}
This test precedes any conditioning on chain labels or acceptance.

An index packet for $\{1,\ldots,J\}$ uses
$e=\max(1,\lceil\log_2 J\rceil)$ independent auxiliary bits. Accept
the binary integer if it is below $J$, then add one. The probability
of acceptance given enough bits is at least $1/2$.

\subsection{Conditional uniforms and inversion}\label{sec:law}
The following common argument specifies how the finite operations
will be interpreted. A request always remains at its original primary
row. An assignment gives it the two required values from disjoint
resources, possibly packaged together. All orders are by increasing
row and slot, with fixed orders on finite sets. Membership, acceptance,
rejection and unused coordinates are recorded without the two usable
values. On rejection one may record the entire original packet.
Marks and packet labels are preserved.

\begin{lemma}[Independent trials]\label{lem:trials}
Suppose a stage uses the structural and packet labels, arrival records
and signs to cancel disjoint opposite pairs and assign distinct fresh
packets to all other requests. Suppose it examines no usable packet
value or current live point in making these decisions. Conditional
on the past common records and labels, the remaining requests have
independent branch trials with probabilities $p_F,p_G,1-p_F-p_G$
at their respective states. Given the new records, surviving points
are again independent uniforms in the prescribed sets. The same
statements hold in reverse.
\end{lemma}
\begin{proof}
Initially this is the product law for primary points and the
partition into uniform packet values just described. Conditional
on the records, cancellation retires whole independent pairs.
Distinct assigned values stay independent of all live points and
of the unused fresh values. Lemma~\ref{lem:device} partitions their
products into equal terminal lists or copies of full uniform sets
with common labels. Multiplication gives the assertion for any
finite collection of operations. Conditional cylinder probabilities
then give it for a countable layer. The operation at the next stage
uses only the common records, so the assertion iterates.
\end{proof}

Thus one can analyze the requests using independent trials sampled
in advance, independently of geometry. Only trials reached by the
rules are exposed. We call this the virtual experiment. At each
stage the incoming list has its virtual law by the preceding stages.
We will prove allocation succeeds under that law before applying
Lemma~\ref{lem:trials} to the new stage. More explicitly, the joint
law of the common structural and packet labels and all past branch
choices is obtained by sampling the labels first and generating
the choices from independent trials, by iterating the conditional
probabilities in the lemma. Hence for a statistic of incoming lists
and packet availability we can generate fresh iid slot data for
the labels, independently of the virtual trials. This observation
will allow local independence estimates even when the previously
assigned packets themselves came from distant cells. The actual
maps use only input symbols.

Here is the limit argument whenever assignments succeed, all histories
terminate and packets are used at most once. First ignore payloads.
Stop at a finite stage and pair outstanding live sets by arbitrary
bijections of their equal cardinalities. Leave future resources
alone. Decoding through the recorded copies gives an invertible
transformation with the prescribed opposite law on the nonpayload
coordinates, by the conditional cylinder proof above. Each coordinate
stabilizes since the histories using it terminate. Passage to the
limit on cylinders gives the opposite product law. Running the rules
from that side recovers every decision inductively, because any later
choice in an entire copy preserves all earlier common records. Terminal
orders are paired inversely. This gives inverse maps on invariant
conull sets. When a level has countably many retries we first use
this argument at a retry cutoff within that level and then at the
level cutoff. The same reasoning leaves the live points destined
for later levels conditionally uniform.

Finally copy payloads where neutral bits stay fixed. In each terminated
history, or each pair joined by cancellation, concatenate the primary
payloads and those at changed neutral sites in site and slot order,
and cut at the required new lengths. Total length agrees by telescoping
$s=x+t$ on promotions, fixed $t$ on retries, and equality of terminal
rank sums. The offset in a neutral piece is fixed by its label.
Any primary bits designated as local copies are set aside first.
Conditional on all nonpayload data these are disjoint permutations
of independent bits on finite groups. The same changed sites occur
in reverse, proving invertibility and the full product law. All
rules commute with shifts and are measurable as countable limits.

\subsection{Counting and physical distance}
We repeatedly sum charges from starts to sites by stationarity.
For nonnegative equivariant charges $c(x,y)$ the expected outgoing
and incoming totals at zero are equal by translating each summand.
In particular for a partition into finite intervals, the start
intensity times the mean length at a start is one. A typical row
sees the start law biased by length divided by its mean, with a
uniform offset in that interval. For iid successive intervals the
adjacent ones still have their start law. A geometric cell length
below counts the starting row and has support $1,2,\ldots$.

A successful row read of radius $t$ at an active origin can be made
in a physical window of radius $C t$ if it contains enough active
sites on either side, including the extra left endpoint to determine
the first gap. Failure of this condition has probability $O(e^{-ct})$
by the binomial bound. The union bound requires no independence of
marks and gaps. Inactive sites simply copy. Thus a row tail estimate
transfers with a constant rescaling and an exponential error. This
also transfers \eqref{eq:gauge}, by summing over dyadic scales for
the eventually increasing gauge, whose ratio at consecutive dyadic
points tends to two.

\section{The signed construction}\label{sec:signed}
\subsection{The two laws and all destinations}
Fix $k\ge3$, an integer $a_0>k-1$ and a small rational $\epsilon>0$.
For the coefficients $d_x$ of $(1-z)^{k-1}$, extended by zero, put
\[
 P_0=U_{a_0}+\epsilon d,\qquad Q_0=U_{a_0}-\epsilon d .
\]
A row carries a fair bit $h_0$ giving sign $+$ for zero, $-$ for one.
Conditional on the sign, take a uniform point of a set of size $M_0$
with rank law $P_0$ for plus and $Q_0$ for minus, with $M_0$ clearing
both denominators. Append $a_0+x+h_0$ fair bits at rank $x$, copying
the extra $h_0$ bits separately. Interchange the laws at the target.
The difference of the two primary generating functions $\E z^I$ is
\begin{equation}\label{eq:init}
 z^{1+\log_2 M_0+a_0}\epsilon(1-z)^k .
\end{equation}
Indeed after including the $2^{a_0+x+h_0}$ payload choices the
mass at rank $x$ given sign is exactly its stated probability.
The inactive alternative cancels, activity contributes $z/2$, and
the common independent coordinates contribute a factor equal to
one at 1. Applying $(z\,d/dz)^j$ gives first discrepancy $k$ with
gap $(-1)^k k!\epsilon/2$.

We prescribe laws depending only on level $i\ge0$ and retry number
$f\ge0$. Let
\begin{gather}
 D_i=(i+1)^{10},\quad a_{i+1}=\Lambda(i+2)a_i,\quad
 V_i=a_iD_i,\quad n_i=2^{\lceil\log_2(V_i^2)\rceil},\label{eq:scales}\\
 \theta_f=\frac1{256(f+1)^2},\qquad
 \alpha_f=\prod_{l<f}(1-\theta_l)>1/2 .
 \label{eq:alpha}
\end{gather}
Choose the integer $\Lambda$ large so $a_i/D_i$ grows by at least
two per step. For $\eta=2^{-24}$ let $g(v)$ equal one through
$|v|=1-2\eta$ and zero from $|v|=1-\eta$ onwards. In between use
$1-3w^2+2w^3$, $w=(|v|-1+2\eta)/\eta$. Normalize
$g(t/a_{i+1})$ on the integers to the probability $K_i(t)$.
Use $K_{i:j}=K_i*\cdots*K_{j-1}$, with the empty product the mass
at zero. Set
\begin{equation}\label{eq:laws}
 \Delta_0=P_0-Q_0,\quad \Delta_j=(V_j/V_0)K_{0:j}*\Delta_0,\qquad
 P_{j,f},Q_{j,f}=U_{a_j}\ \pm\ \Delta_j/(2\alpha_f).
\end{equation}
Their means are zero since $\Delta_0$ has zero mass and first moment.
For $j>i$ the support of $K_{i:j}$ lies in
$[-(1-\eta/2)a_j,(1-\eta/2)a_j]$, with room for adding $[-a_i,a_i]$,
by $\sum_{l<j}a_l\le\eta a_j/2$ for large $\Lambda$.
Interpolate just the last kernel by its defining formula, convolving
with the earlier discrete probability. Its supremum, derivative bound
and derivative Lipschitz bound are at most $C/a_j,C/a_j^2,C/a_j^3$,
respectively, since the normalizing sum is at least $3a_j/2$.
Taylor expansion against $\Delta_0$ gives
\[
 \|\Delta_j\|_\infty\le
 C(V_j/V_0)a_j^{-3}\sum_x x^2|\Delta_0(x)|.
\]
Thus a single sufficiently small $\epsilon$ gives
$|\Delta_i|\le (D_i/a_i)U_{a_i}$, including at zero. All retry laws
lie between $U_{a_i}/2$ and $2U_{a_i}$.

At $(i,f)$ take as destination the least $j=J(i,f)>i$ with
\begin{equation}\label{eq:jump}
 a_j/a_i\ge C_8(f+1)^4D_j/D_i .
\end{equation}
The destination is nondecreasing in $i$ at fixed $f$ by growth of
$a_i/D_i$. We have
\begin{equation}\label{eq:ratios}
 j-i\le C+4\log_2(f+1),\quad D_j/D_i\le C(f+1),\quad
 V_j/V_i\le C(i+2)(f+1)^7.
\end{equation}
The first bound uses doubling, the second the boundedness of
$(1+C+4\log_2(f+1))^{10}/(f+1)$. For the third, minimality gives
$a_j/a_i\le C(j+1)(f+1)^4D_j/D_i\le C(i+2)(f+1)^6$, using the
last multiplier $\Lambda(j+1)$.

Set $b=b_{if}=2a_j$, $\lambda=1/4$, $\rho=3/4$ and use
\begin{equation}\label{eq:signedstep}
 c(t)=\lambda(2b+1)K_{i:j}(t),\qquad
 p_G=\frac{\lambda V_i}{\alpha_f V_j},\qquad p_F=\rho(1-\theta_f).
\end{equation}
The normalizing bound gives $c\le1$ and the support condition holds.
The column difference is $(\lambda/\alpha_f)K_{i:j}*\Delta_i
=p_G\Delta_j$. Hence promotion gives precisely $(j,0)$, regardless
of route, and \eqref{eq:retry} gives $(i,f+1)$.
Increasing $C_8$ gives $p_G\le\theta_f/10$ and
$2a_i L_c\le\theta_f/2$ since $L_c\le C/a_j$.

Take $H_i=C_2D_i$ for a large integer $C_2$. The terminal and
cancellation displacements and the additive term in \eqref{eq:back}
are at most $H_i/2$ by the choice of $C_2$. Then choose $C_8$
large enough that $C a_i H_j/(\theta_f a_j)\le H_i/2$ in
\eqref{eq:back}. The constants used here are uniform for all
sufficiently large $\Lambda$. By backward induction along any
terminating history, the old rank moves by at most $H_i$.
The neutral displacement is therefore bounded, for every terminating
completion, by
\begin{equation}\label{eq:h}
 h_{if}=H_i+H_j\le C(i+2)^{10}(f+1).
\end{equation}
Indeed $t=s-x$ except that retries keep $t$ fixed. Increase $\Lambda$
if necessary for $h_{if}\le b_{if}$.

Fix one common set size per state. The cubic cutoff has denominator
dividing a constant times $a_l^3$ on width $a_l$, so the normalized
kernel has a common denominator $O(a_l^4)$. One such factor per
level suffices for convolution. Since $\log a_j=O((j+1)\log(j+2))$,
the sizes in Lemma~\ref{lem:device} and the common denominator of
\eqref{eq:retry} can all be chosen with bit length
$O((j+2)^2\log(j+2)+(f+1)\log(f+2))$. This includes the products
in $\alpha_f$ and both next states. Thus the index bit length is at
most
\begin{equation}\label{eq:A}
 A_{if}=C_A(i+2)^4(f+1)^4
\end{equation}
by \eqref{eq:ratios}. Copy counts absorb differences between routes.

\subsection{Cancellation and the trial law}\label{sec:charge}
Use one independent height of tail $2^{-t}$ at each row. At scale
$n$, a power of two, start a cell if the height is at least
$\log_2 n$. A cell extends up to but excluding the next start. The
partitions are nested. At a typical start cell lengths are iid
geometric with mean $n$. In a coarser cell the number of finer cells
is geometric with mean the scale ratio, independent of their data
up to the finer threshold. Indeed conditional on all tests up to
that threshold, the excesses at starts are independent fresh heights.

At level $i$ collect arrivals from all smaller levels at their
original rows, initially all primary points at level zero. In each
$n_i$-cell cancel as many opposite pairs as possible in order within
each sign. Only survivors make requests. Retry without new cancellation.
A promotion jumps to its specified later level. At a fixed level run
all retries before processing the next level.

In the virtual experiment, starting just after cancellation at $i$,
the chance of reaching attempt $f$ is $\alpha_f\rho^f$. The chance
of jumping on that attempt to $j=J(i,f)$ is
$\lambda\rho^f V_i/V_j$. Let $r_{ij}$ sum the latter probabilities
for destination $j$. By \eqref{eq:ratios},
\begin{equation}\label{eq:weights}
 \sum_{j>i}r_{ij}V_j=V_i,\qquad
 \sum_{j>i}r_{ij}V_j^2\le C(i+2)V_i^2.
\end{equation}
The probability $t_{ij}$ of visiting $j$ from $i$ if future
cancellations are suppressed is at most $V_i/V_j$ for $i\le j$.
This follows backwards from $t_{jj}=1$, $t_{lj}=0$ for $l>j$,
and $t_{ij}=\sum_{l>i}r_{il}t_{lj}$ for $i<j$.

\begin{lemma}[Signed counts and arrivals]\label{lem:counts}
In a typical $n_i$-cell at a start write $Y_i$ for the signed sum
after cancellation, $Z_i$ for the number of arrivals before it.
For $B_i=C_B(i+2)^4$ with a sufficiently large fixed constant,
\begin{equation}\label{eq:counts}
 \E e^{|Y_i|/B_i}\le4,\qquad \|Z_i\|_2\le C(i+2)^6 .
\end{equation}
\end{lemma}
\begin{proof}
Fix the geometry of a typical $n_j$-cell with $N$ rows. Reveal
the independent signs one by one, placing weight $\sigma t_{0j}$
for sign $\sigma$. In increasing order of levels below $j$, expose
the destinations of survivors with all their retries integrated
out. A live point of level $i$ has weight $\sigma t_{ij}$. Opposite
weights cancel exactly. A jump replaces the weight by $\sigma t_{lj}$
and termination by zero. The total weight is a martingale with final
value $Y_j$, as all lower cancellation cells are internal. Each
increment is bounded by one in absolute value. Its conditional
variance at $i$ is at most $\sum_l r_{il}(V_l/V_j)^2$. By
\eqref{eq:weights}, including the initial signs, a bound for the
sum of conditional variances is
\begin{equation}\label{eq:Q}
 Q_j=C\left(\frac{N}{n_j}+
 \sum_{i<j}(i+2)\frac{n_i}{n_j}
 \sum_{\text{$i$-cells inside}}|Y_i|\right).
\end{equation}
Here and below an $i$-cell means an $n_i$-cell. Given the geometry
there are finitely many exposures, padding by zero increments if
needed.

Assume the first bound of \eqref{eq:counts} at smaller levels and
average over geometry. The number of $i$-cells is geometric of mean
$\mu=n_j/n_i$, independent of their iid internal signs and trial
data relevant to $Y_i$. For absolute large $C$,
\[
 \E\exp\left(\frac{\sum |Y_i|}{C\mu B_i}\right)\le2 .
\]
Indeed the single-cell moment is at most $4^{1/(C\mu)}$ by convexity
of log moments. For a geometric count of mean $\mu$ the generating
function is $z/(\mu-(\mu-1)z)$, bounded by two at that argument
for large $C$. The same estimate holds for $N/n_j$ up to a constant.
Convexity with weights proportional to $1,(i+2)B_i$ now gives
\[
 \E\exp\left(\frac{Q_j}{C'(1+\sum_{i<j}(i+2)B_i)}\right)\le2 .
\]
This step uses no independence across levels. For a centered increment
$D$ bounded by one, conditional Taylor expansion for $|z|\le1$
bounds its conditional exponential moment by
$\exp(2z^2\E(D^2\mid\text{past}))$. Iteration with the variance
compensator and \eqref{eq:Q} gives $\E e^{zY_j-2z^2Q_j}\le1$.
Use Cauchy--Schwarz at $z=\pm2/B_j$ to bound
$\E e^{\pm Y_j/B_j}\le(\E e^{8Q_j/B_j^2})^{1/2}\le2$.
Indeed $B_j^2\ge16C'(1+\sum_{i<j}(i+2)B_i)$ on enlarging $C_B$.
This proves the induction including $j=0$.

Arrivals at $j$ directly from $i<j$ are a geometric sum of mean
count $\mu$ of independent thinnings $\Bin(|Y_i|,r_{ij})$.
Here $\mu r_{ij}\le C(i+2)$ by \eqref{eq:weights}. The second
moment is bounded by
$C(\mu r_{ij} B_i+\mu^2r_{ij}^2 B_i^2)$ using the binomial second
moment and the bound $2\mu^2$ for the second moment of the count.
Sum the norms over $i<j$, using the row count at level zero.
\end{proof}

\subsection{Requests and grades}
For attempt $(i,f)$ use allocation cells of mean
$n_{if}=n_i2^{\lfloor f/64\rfloor}$ from the same heights. They need
not lie inside the destination cells. Under the virtual law the
request lists and internal data in successive allocation cells are
iid at a start. The request count is the sum of thinnings of
$|Y_i|$ with probability $\alpha_f\rho^f$ over a geometric number
of constituent cells. Its exponential moment at $1/A_{if}$ is at
most four after enlarging $C_A$. Indeed the moment per constituent
is at most $\E e^{2\rho^f|Y_i|/A_{if}}\le4^{2\rho^f B_i/A_{if}}$.
Use the preceding geometric formula and
$2^{\lfloor f/64\rfloor}\rho^f\le1$.
For grade $r=0,1,\ldots$ define
\begin{equation}\label{eq:grades}
 V=V_*(i+f+2)^3,\quad T_r=V2^{9r+2^r-1},\quad v_r=V2^{9r},\quad
 N_{ifr}=n_{if}T_r .
\end{equation}
Here $V_*$ is a large fixed integer and $V$ is distinct from the
weights $V_i$. We supply neutral and index packets separately.
A packet is anchored at a start, and is eligible only if the next
delimiter is at most $T_r$ allocation cells to the right, counting
cell difference from its anchor. Failure of this test is permanent
for that packet.

\subsection{Sharing neutral slots across levels}\label{sec:share}
Use the prefix construction with one neutral category per $(f,r)$
and one index category per $(i,f,r)$, with target means
\begin{equation}\label{eq:qs}
 q^N_{fr}=C_9(f+1)^{17}2^{-\lfloor f/64\rfloor}2^{1-2^r},
 \qquad q^I_{ifr}=C_9 A_{if}^2 v_r/N_{ifr}.
\end{equation}
Their square roots are summable by \eqref{eq:scales} and
\eqref{eq:grades}. Read each category in subsequence order.
In an index subsequence place independent starts with dyadic
probability between $1/(4e)$ and $1/(2e)$, using its required bit
length $e$. Use the first $e$ auxiliary bits before the next start,
rejecting on insufficient length or failed integer test.

In a neutral subsequence use one common height $W$ per slot. Level $i$
starts a component and a bundle, respectively, at thresholds
\[
 d_{if}=\lceil\log_2(C_5 b_{if}^2)\rceil,\qquad
 e_{if}=d_{if}+\lceil\log_2(C_6 h_{if})\rceil .
\]
Both are nondecreasing in $i$ by \eqref{eq:jump}. Thus the component
partitions are nested and the bundle partitions are nested. At a
fixed level the bundle starts independently thin the component starts.
Give each position a separate immutable label equal to $i$ with
probability $s_i\asymp c_*(i+2)^{-4}$ or blank, by prefix sampling,
with $\sum_i s_i$ arbitrarily small.

Select a level-$i$ bundle when its first position has label $i$.
Reserve for it every position inside not already reserved by a
smaller level. Reserve these positions even when the packet is
rejected, ineligible or never assigned. This depends only on marks.
In each original component of the selected bundle use the ordered
remaining list for the neutral construction. Empty lists are harmless.
All earlier bundles needed to determine the lists lie inside the
bundle by nesting. Thus a complete bundle including its next delimiter
suffices. Conditional on the marks the reserved sets are disjoint.
Conditional also on their packet labels, all usable values are
independent uniforms, as required by Lemma~\ref{lem:trials}.

\begin{lemma}[Supply]\label{lem:supply}
At an allocation-cell start, in $T_r$ consecutive cells, let $S$
count eligible packets of one specified kind anchored there. For
any fixed large $K$, choosing $C_9$ sufficiently large gives
\begin{equation}\label{eq:supply}
 \Prob(S<K A_{if}v_r)\le C e^{-cT_r}+C e^{-c C_9 A_{if}v_r}.
\end{equation}
\end{lemma}
\begin{proof}
There are at least $c n_{if}T_r$ rows except with probability
$Ce^{-c'T_r}$ by the binomial upper tail for starts. Conditional
on the row length the numbers of category slots are binomial and
independent of these starts. We give tests on disjoint consecutive
chunks of the respective subsequences. Include the right delimiter
in each test, so a successful packet is automatically eligible.
For indices a chunk of $C_7e$ slots suffices with probability bounded
below. Find a start in the first third, require the next gap between
$e$ and $C_7e/2$, and apply the uniform integer test.

For neutral slots write $h=h_{if}$ and $b=b_{if}$. In $C_7hb^2$
slots one can find with probability bounded below a whole level-$i$
bundle having at least $C_{10}h$ components of original length
$\ge2Cb^2$, with $C$ the walk constant and $C_{10}$ as large as
needed. In detail, find a bundle start in the first third. The
geometric number of components to the next bundle start lies between
$C_6 h$ and $2C_6 h$ with uniformly positive probability, allowing
integer rounding. Conditional on this number the lengths are
independent geometric variables with means between $C_5 b^2$ and
$2C_5 b^2$. Choose $C_5$ large, then $C_6$ so the binomial lower
tail for the long components is below $1/4$. Choose $C_7$ large
so the chance of overrunning the chunk under this count restriction
is below $1/4$ by the first moment bound. These tests use only heights.

Given this geometry select the bundle with probability $s_i$.
Conditional on its start label, the probability of an earlier
reservation at a specified site is at most $\sum_{l<i}s_l$. Indeed
each earlier containing bundle has one possible start, and a start
coinciding with the selected start cannot have an earlier label.
The expected fraction of long components losing more than half
their sites is at most $2\sum_{l<i}s_l$. By Markov's inequality with
positive probability at least half retain half their sites. Given
the resulting lists the independent walk tests and then the full
piece estimate give a usable packet with probability bounded below
for large $C_{10}$. Thus a chunk succeeds with probability at least
$c s_i$. All earlier reservation tests are internal to the chunk,
so conditional on category positions these trials are independent.

The expected opportunities times the label probability have the
following lower bound up to constants:
\begin{equation}\label{eq:surplus}
 \frac{\bar q^N_{fr} n_{if}T_r s_i}{h_{if} b_{if}^2}
 \ge c C_9(i+2)^4(f+1)^4 v_r .
\end{equation}
Use $b_{if}\le C a_i(i+2)(f+1)^6$, \eqref{eq:h} and
$n_i\ge a_i^2(i+1)^{20}$. The powers left are $20-10-2-4=4$
and $17-1-12=4$. For indices the corresponding bound is
$\bar q^I_{ifr} n_{if} T_r/e\ge C_9 A_{if} v_r$.
Apply the binomial lower tail first to category counts, then to
complete chunks, absorbing rounding and fixed constants by $C_9$.
This proves \eqref{eq:supply}.
\end{proof}

\subsection{A bounded search for assignments}
For each kind separately, at grade $r$ put all requests still
seeking it before all eligible supplies in each allocation cell.
Within each list use row and slot order. Match each request as an
opening parenthesis to the first subsequent closing supply where
the running excess from that opening returns to zero. Retain only
pairs spanning at most $2T_r$ cells. Intervening openings must
close first, so retained pairs are disjoint. An assignment of one
kind stands while the other is sought.

\begin{lemma}[Unassigned packets and waiting counts]\label{lem:grade}
Given the incoming request list for this attempt and the slot data,
both the status of a request through grade $r$ and all possible claims
on a grade-$r$ packet can be determined within $10T_r$ allocation
cells on either side of their respective anchors. If $X_r(I)$
counts requests still waiting for this kind in an interval $I$ of
$T_r$ cells at a typical start, then with $\tau_r=\tau_0 128^{-r}$,
\begin{equation}\label{eq:wait}
 M_r:=\E[\exp(\tau_r X_r(I)/A_{if})-1]\le C\exp(-cV2^{2r}).
\end{equation}
\end{lemma}
\begin{proof}
A request looks forward $2T_r$ cells and packet eligibility looks
another $T_r$ ahead. A packet tests openings at most $2T_r$ behind
and repeats their forward tests. An ineligible packet can be excluded
by absence of a delimiter within its cap. For earlier grades expand
the needed list by these same bounds. The sum is below $10T_r$
since the scale ratios are at least $2^{10}$. Thus even a packet
left unused has a bounded test from its anchor. To find a possible
anchor from an index slot it suffices to look back $T_r$ cells,
since a larger separation would make it ineligible. Neutral bundle
membership from an arbitrary slot is handled in Section~\ref{sec:read}.

Write $I'$ for the next $T_r$ cells, $X_{-1}$ for the initial list
and $Z=X_{r-1}(I\cup I')$. If any request in $I$ survives, it
has not closed through $I'$, so $Z>S(I')$. Put $A=A_{if}$ and
$B_r=\E e^{2\tau_r Z/A}$. At grade zero independence of successive
cell data in the virtual experiment gives $B_0\le4^{4\tau_0 V}$
for $2\tau_0\le1$. At grade $r\ge1$, split $I\cup I'$ into
$2T_r/T_{r-1}$ intervals of size $T_{r-1}$, coloring by index
modulo 64. Within a color the preceding-grade counts are independent
by the dependence bound and the iid virtual data. In particular
successive allocation cells include the original slot marks and
bits used to test eligibility, without conditioning them on distant
packet labels. H\"older's inequality over colors, using
$2\cdot64\tau_r=\tau_{r-1}$, gives
\[
 B_r\le (1+M_{r-1})^{2T_r/T_{r-1}} .
\]
This is at most two under the preceding induction bound for large
$V_*$ since $\log(2T_r/T_{r-1})=O(1+2^r)$.

On $Z>K A v_r$ use the doubled exponential. Otherwise survival
requires deficient supply, to which we apply Cauchy--Schwarz.
Thus
\[
 M_r\le B_r e^{-\tau_r K v_r}
 +\sqrt{B_r}\big(Ce^{-c T_r}+Ce^{-c C_9 A v_r}\big)^{1/2}.
\]
First take $\tau_0$ small enough for the length deviation in
\eqref{eq:supply} to absorb the grade-zero factor. Then take $K$
large, $C_9$ large after $K$, and finally $V_*$ large for the
induction. Both $T_r$ and $\tau_r v_r/\tau_0$ are at least $V2^{2r}$.
This proves \eqref{eq:wait} without independence of supply and demand.
\end{proof}

In one cell the expected number left waiting is bounded by
\begin{equation}\label{eq:waiting}
 C A_{if}128^r e^{-cV2^{2r}}
\end{equation}
by $e^x-1\ge x$. Hence all requests are supplied almost surely.
Induct over levels and, within each level, over retries, applying
Lemma~\ref{lem:trials} after the preceding allocation proof at each
step. The chance of retrying forever at one level is zero. The
limit at a fixed level follows by stopping after finitely many
retries as in Section~\ref{sec:law}. This justifies the virtual
law at the next level, including the iid internal counts needed
in Lemma~\ref{lem:counts}. The expected arrival density at level $i$
is at most $C(i+2)^6/n_i$ by transport, summable in $i$.
Consequently every path ends almost surely, simultaneously at
countably many rows. The limit and payload construction in
Section~\ref{sec:law} gives mutually inverse measure-preserving maps.
It remains to bound the radius, including for unused slots.

\section{Reading the signed code}\label{sec:read}
Let $T$ be a large row budget and put
\[
 L=\log(2+T),\qquad U=T/L^{10},\qquad W_T=T/L^6 .
\]
There are two distinct tasks. A slot must find out whether it can
be used. If it is assigned and could change, the final value can
require the entire path of its primary point. We bound the probability
of failure within $O(T)$ rows for each task, in either direction.

\subsection{A simultaneous test for all large neutral levels}
By \eqref{eq:qs} the total densities of index categories with
$i+f+2^r>C L$ and neutral categories with $f+2^r>C L$ are $O(T^{-3})$
for a sufficiently large constant $C$. Indeed polynomial factors
are absorbed by exponential decay in $f,2^r$ and, for indices, in $i$.
On the retained ranges, for $i=O(L)$, we have $v_r=O(L^{12})$ and
\begin{equation}\label{eq:powers}
 \bar q^I_{ifr}\le C L^{28}/N_{ifr},\qquad
 \bar q^N_{fr}/b_{if}^2\le C L^{49}/N_{ifr}.
\end{equation}
The first uses $A_{if}^2=O(L^{16})$, the second uses
$n_i/a_i^2\le2D_i^2$ and $17+20+12=49$. Charge the entire index
category when $N_{ifr}>U$.

Fix a remaining neutral pair $(f,r)$. Let $i_0$ be the first level
with $N_{ifr}>U$, so $i_0=O(L)$ by growth in $i$. At every smaller
level a full bundle around a specified position can be read to both
delimiters within $W_T$ rows except with probability smaller than
every inverse power of $T$, simultaneously for all positions in
$[-8T,8T]$ and all such choices. Indeed bundle starts in the full
slot line have iid indicators of mean
$(\bar q^N_{fr}/m_*)2^{-e_{if}}\ge c/N_{ifr}$ by \eqref{eq:surplus}.
Thus the failure probability is at most $C\exp(-c L^4)$ per search,
and only polynomially many searches are involved. This determines
all reservations below $i_0$.

Remove these reserved positions. Cut the remaining list at every
\emph{original} mark $W\ge d_{i_0 f}$, even if the marked position
has been removed, with the cut just before that position. Between
two such cuts the remaining positions stay consecutive within a
component at all higher levels until first reservation. Indeed no
higher component or bundle boundary can intervene, and a selected
bundle takes the entire remaining part. Consequently a flip at
\emph{any} first reservation at level $i\ge i_0$ requires an adjacent
minimum on the observed part of this list. This tests an unreserved
slot as well, without deciding whether it will ever be reserved.

For the probability calculation take a deterministic interval of
$T$ rows and cut its lists as above. Conditional on the structural
marks, bits on the remaining lists are independent fair bits.
Lemma~\ref{lem:min} bounds expected candidates per list by a constant.
The radius-$T$ test centered at each row sees at least its portion of
this interval and can only remove candidates. Averaging over centers
and using stationarity gives density at most
\[
 C(1/T+\bar q^N_{fr}2^{-d_{i_0 f}})
 \le C(1/T+L^{49}/N_{i_0 f r}).
\]
One can calculate this ideal bound before adding the small probability
of a failed delimiter search. Summing over at most $O(L^3)$ choices
of indices, the entire cost so far is $O(L^{62}/T)$.

\subsection{Reconstructing earlier requests}
For each $(i,f)$ with $n_{if}\le U$, call the attempt moderate and
let $r_*$ be the largest grade with $N_{ifr_*}\le W_T$. This exists
since $i+f=O(L)$ and $V=O(L^3)$. Uniformly,
$V2^{2r_*}\ge cL^2$. If $i+f\ge L^{3/4}$ use $V$ alone. Otherwise
$\log n_{if}=O(L^{3/4}\log L)=o(L)$ and maximality in
\eqref{eq:grades} gives $2^{r_*}\ge cL$.

Except with probability $O_b(T^{-b})$ for every fixed $b>0$, the
following estimates hold simultaneously in $[-6T,6T]$.
All moderate requests anchored there are served by their respective
$r_*$. All moderate allocation and cancellation cells meeting the
interval have length at most $C n_{if} L^2$ at their respective
scales (use $f=0$ for cancellation), and the preceding short bundle
searches succeed. For the first assertion transport \eqref{eq:waiting}
from starts to waiting rows, dividing by $n_{if}$, and take a union
over rows and attempts. The polynomial factors, including $128^{r_*}$,
are absorbed by $\exp(-c L^2)$. For the second, a cell containing
a fixed row has tails bounded by looking for a start on each side,
using the geometric bound. These will be called the uniform estimates.

An early level may nevertheless need many retries. For $1\le S\le U$
let $\mathcal E_S(y)$ be the event that within $5T$ rows of $y$
some actual attempt has $n_i\le S$ but $n_{if}>U$. The same bound
below holds with $7T$ in place of $5T$. The attempt density is at
most $4B_i\rho^f/n_i$ by \eqref{eq:counts}. Since
$\rho^{64}<2^{-24}$, summing the geometric tails gives
\begin{align}
 \Prob(\mathcal E_S(y))&\le
 CT\sum_{n_i\le S}\frac{B_i}{n_i}\left(\frac{n_i}{U}\right)^{24}
 \le C L^{245}(S/T)^{23},\label{eq:exception}\\
 \Prob(\mathcal E_S(y))^{1/2}&\le C L^{11} S/T .\label{eq:interpolate}
\end{align}
Here $\sum_{n_i\le S}B_i=O(L^5)$ and the last step uses
$\min(1,x^{23/2})\le x$ with $x=C L^{245/23}S/T$.

On the uniform estimates and off $\mathcal E_S(y)$, all required
records through levels $n_i\le S$ near $y$ can be reconstructed
starting from any central interval of length $O(T/L^4)$ with an
additional $o(T)$ margin. To see this, process all such levels in
order. Cancel within whole cells, then compute outcomes in increasing
retry order. At each step keep the input live points, common labels
and destinations at their original rows, including jumps over
intermediate levels. In particular no final output of a surviving
point is needed. To run the grades on an interval expand by
$10T_{r_*}$ allocation cells on both sides by Lemma~\ref{lem:grade},
allowing a further constant number for boundaries. The packet
eligibility check either reaches the next delimiter within its cap,
including all earlier reservations by nesting, or declares the
packet ineligible. This works also for grades above $U$ in row
scale but below $W_T$, since it starts from the proposed anchor.
The required expansion is $O(W_T L^2)=O(T/L^4)$ per layer. Start
with these margins and trim one after each layer. There are $O(L^2)$
layers, so the expanded interval fits. If a required request remains
unresolved at the cutoff, a cell cannot be bracketed or an excessive
retry is encountered, the procedure can report failure. Success
certifies the decisions for every terminating completion. Absence
of the exceptional event is used only to bound the chance of failure.

In particular a slot query with $N_{ifr}\le U$ can locate and test
its packet and rebuild the needed incoming lists through $i$ with
$S=N_{ifr}$. For a history ending at level $j$ use $S=n_j$ at its
primary row. The terminal cancellation cell includes the partner's
arrival, and the reconstruction keeps its earlier records as well.

\subsection{Counting failures at the queried sites}
Fix a triple with $N=N_{ifr}\le U$. In an interval of $T$ rows
count all index slots of this category. For neutral slots count
only the last unmatched zero and first unmatched one in each
actual remaining component at this level, before allocation.
Membership in the small-level bundles has already been tested.
There are at most two such positions per original component and
at most one component crossing the left endpoint without a start
inside. By the binomial second moment for index counts and for
component starts, \eqref{eq:powers} bounds the $L^2$ norm of
either count by $C L^{49} T/N$. Here $L^2$ norm means the square
root of the second moment.

All centers in that interval share a single enlarged exceptional
event from \eqref{eq:exception} with $S=N$. Multiply its indicator
by the count, take expectations by Cauchy--Schwarz, and divide by
$T$ using stationarity. The density of candidates for which this
exception can defeat the read is at most
\begin{equation}\label{eq:packetfailure}
 \frac{C L^{49}}{N}\frac{L^{11}N}{T}=\frac{C L^{60}}{T}.
\end{equation}
A union over individual centers before this calculation would lose
the needed power of $T$. The uniform-estimate failures are negligible
also after enlargement by a fixed factor. Summing over $O(L^3)$
triples gives $O(L^{63}/T)$, including tests of unused packets.

For $n_j\le U$ the count of arrivals before cancellation in $T$
rows has norm at most $C L^7 T/n_j$. Indeed except with probability
smaller than every inverse power, at most $C L^2 T/n_j$ cells meet
the interval and all their starts lie in the interval enlarged
by $T$ on each side, by the binomial and geometric bounds. On this
event the squared count is at most this cell bound times the sum
of squared arrival counts over those starts. The expectation of
the latter sum is at most $C(T/n_j)(j+2)^{12}$ by
Lemma~\ref{lem:counts}. On failure the actual interval has at most
$T$ primary rows. Using \eqref{eq:interpolate} with $S=n_j$ as
in \eqref{eq:packetfailure} gives density $O(L^{18}/T)$ for bad
arrivals per such level.

A path uses its primary site and at most $A_{if}+2h_{if}$ potentially
affected positions per attempt, including all payload changes.
Discard paths with any $i+f>C' L$ at total possible-site density
$O(T^{-3})$ for sufficiently large $C'$. Indeed the number of
positions on a path is polynomial in its maximum $i+f+2$, since
the ordered states do not repeat. Charge this polynomial to a
maximizing attempt and sum against $4B_i\rho^f/n_i$. Immediate
cancellation needs no packet. Remaining paths have $O(L^2)$
attempts of at most $O(L^{11})$ positions each. The primary density
reaching any $n_j>U$ is at most
$\sum_{n_j>U}C(j+2)^6/n_j=O(L^{16}/T)$ by geometric growth.
For paths ending below this cutoff sum the bad-arrival estimate
over $O(L)$ levels. Transport these charges from each primary row
to its own possibly affected positions. Even after multiplication
by $O(L^{13})$ the result is $O(L^{63}/T)$.

A slot requiring a value first finds its requesting row within
$O(T)$ and then uses the primary read there. All undecided coordinates
lie in the preceding bounds. Thus the row radius exceeds $CT$ with
probability $O(L^{63}/T)$ in each direction. Successful reads are
finite certificates, and the failure bound tends to zero. The
physical conversion of Section~\ref{sec:resources} proves the tail
in \eqref{eq:signed}. The contribution of $2^m\le R<2^{m+1}$ to
the stated expectation is $O((1+m)^{63-C})$ for large $m$.
This proves the construction of Theorem~\ref{thm:A}. Together with
Section~\ref{sec:mean} it gives all the claimed thresholds and the
negative answer to \cite[\S7]{HP}.

\section{An unsigned construction with spare packets}\label{sec:unsigned}
We now prove Theorem~\ref{thm:D}. A fourth vanishing condition allows
requests to be much rarer than available packets. We dispense with
signs and cancellation, and keep one spare in each cell for the next
grade. We use the finite operations of Sections~\ref{sec:device}
and \ref{sec:resources}, with new scales throughout this section.

\subsection{Time order and the primary law}
Choose one row of the following table. The first applies to all
$k\ge4$. The second gives \eqref{eq:gaps} as well.
\[
\begin{array}{ccccc}
 \toprule
 \text{range}&c&u&v&H_0\\ \midrule
 k\ge4&9/8&5/2&17/8&128\\
 k\ge10&2&35/4&17/4&2048\\ \bottomrule
\end{array}
\]
For a sufficiently large integer $M_*$ set
\[
 d_i=64\lceil M_* c^i\rceil,\qquad
 a_i=2^{d_i},\qquad \delta_i=a_i^{-1/64},\qquad V_i=a_i^u .
\]
These $V_i$ are integers. An attempt at $(i,f)$ has parameters
\begin{equation}\label{eq:time}
 j=i+1+\lfloor f/H_0\rfloor,\qquad g=f\bmod H_0,\qquad
 S=2^{\lfloor(v+g/(64H_0))d_j\rfloor}.
\end{equation}
A retry goes to $(i,f+1)$, a promotion to $(j,0)$. Process the groups
$(j,g)$ in lexicographic order. The $j$ states at the same group
use separate resources and do not depend on one another. Both kinds
of transition strictly increase the group. For distinct successive
groups and $\zeta=10^{-7}$,
\begin{equation}\label{eq:sep}
 S_{\rm earlier}\le S_{\rm later}^{1-\zeta}.
\end{equation}
Indeed within a level $1/(64H_0)>\zeta(v+1/64)$ and across levels
$(1-\zeta)cv>v+1/64$. Large $M_*$ absorbs all rounding. There are
$O((1+\log\log x)^2)$ states of scale $S\le x$ for large $x$.

At each active row independently, a copied presence flag has
probability $1/V_0$ of being set. Only then start a point at $(0,0)$.
Use $P_0=U_{a_0}+\epsilon_0 d$, $Q_0=U_{a_0}-\epsilon_0 d$, where
$d$ now consists of the coefficients of $(1-z)^k$. Choose a small
positive rational $\epsilon_0$ and a common set size. At rank $x$
append $a_0+x$ fair bits. Conditional on presence the generating
function difference is $2\epsilon_0(1-z)^k$ times a common monomial.
The activity and presence probabilities multiply the moment gap,
so the physical gap is $(-1)^k k!\epsilon_0/V_0$ and the lower
moments agree by the calculation of \eqref{eq:init}.

\subsection{Transfer with a shrinking transition interval}
Keep \eqref{eq:alpha} and the convolution prescription
\eqref{eq:laws} with these new parameters. For $j\ge1$ normalize
a cutoff on the integers to obtain $K_{j-1}$. It is one through
$|x|=(1-2\delta_j)a_j$ and zero from $(1-\delta_j)a_j$ before
normalization. On the transition use
\[
 G(t)=\sum_{l=0}^{k-1}\binom{2k-1}{l}t^l(1-t)^{2k-1-l},
 \qquad t=(|x|/a_j-1+2\delta_j)/\delta_j .
\]
The derivative telescopes to a negative constant times
$t^{k-1}(1-t)^{k-1}$. Thus $0\le G\le1$, and the constant extensions
give $k-1$ continuous derivatives with Lipschitz last derivative.
The normalizer is at least $2(1-2\delta_j)a_j-1$.
Since $1/c<63/64$, for large $M_*$ we have
$\sum_{l<j} a_l<\delta_j a_j/2$ uniformly in $j$. This follows
by bounding the sum by $2a_{j-1}$ and using
$d_{j-1}\le d_j/c+64$. It gives the support margin including all
previous ranks.

The $k$th finite difference of the last normalized kernel is bounded
in absolute value by $C_k a_j^{-1}(\delta_j a_j)^{-k}$. Indeed
integrate the almost everywhere $k$th derivative over a translated
unit $k$-cube by repeated application of the fundamental theorem
of calculus. The earlier kernels are probabilities, so
\begin{equation}\label{eq:diff}
 \|\Delta_j\|_\infty
 \le C_k(\epsilon_0/V_0)a_j^{u-1-63k/64}.
\end{equation}
All moments of $\Delta_j$ through $k-1$ vanish by convolution.
Both rows of the table satisfy $u+1<63k/64$. Thus we can take
$D=1$ in Lemma~\ref{lem:device} after choosing $\epsilon_0$ small,
including at zero and through all retries.

At the destination $j$ in \eqref{eq:time} put
\begin{gather*}
 b=(1+\delta_j)a_j,\qquad \lambda_j=1-8\delta_j,\qquad
 c_{if}(t)=\lambda_j(2b+1)K_{i:j}(t),\\
 p_G=\lambda_j V_i/(\alpha_f V_j),\qquad
 p_F=(1-\lambda_j)(1-\theta_f).
\end{gather*}
Here $b$ is integral, $a_i+a_j\le b\le2a_j$, and $c_{if}\le1$
by the normalizer bound. Its average on $[-b,b]$ is $\lambda_j$.
Equation \eqref{eq:balance} follows from \eqref{eq:laws}, since
the difference is $p_G\Delta_j$. Uniformly $p_G\le\theta_f/10$,
as $f<H_0j$ and $a_j/a_i$ dominates every fixed power of $j$ for
large $M_*$. The Lipschitz constant of $c_{if}$ is at most
$C_k/(\delta_j a_j)$. Hence $2a_i L_c\le\theta_f/2$ and the slope
$C a_i L_c/\theta_f$ in \eqref{eq:back} is at most $1/2$ by the
same width comparison. The additive term is bounded independently
of all scales. Backward induction gives a constant integer bound
$H$ on old rank changes and $h=2H\le b$ on neutral changes,
increasing $M_*$ if necessary.

All sizes are fixed by state. The transition polynomial has fixed
degree with rational grid and normalization, giving a common
denominator of bit length $O_k(d_j)$ per kernel. Products through
level $j$ have the same order since $\sum_{l\le j}d_l=O(d_j)$.
The extra retry factors use $O((f+1)\log(f+2))=O(d_j)$ bits.
Thus the integer construction requires $e=O_k(d_j)=O(\log S)$
index bits. The bound can be made uniform in large $M_*$ by taking
$\epsilon_0$ an inverse power of two of bit length $O_k(d_0)$,
which suffices for the initial contrast and \eqref{eq:diff}.

\subsection{Request intensity}
Start with the virtual experiment of Lemma~\ref{lem:trials}.
There is no interaction between primary points. Write
$J(i,f)=i+1+\lfloor f/H_0\rfloor$ in this construction.
Starting at level $i$, the probability of promotion on attempt $f$
to $j=J(i,f)$ equals
\[
 (V_i/V_j)\lambda_j\prod_{l<f}(1-\lambda_{J(i,l)}).
\]
Deleting $V_i/V_j$ leaves weights summing to one by telescoping.
Run a purely increasing chain with these weights. For every path
from 0 to $i$ the actual probability conditional on presence is
$V_0/V_i$ times its probability in that chain. Since a level can be
visited at most once, the unconditional arrival probability is
at most $1/V_i$. Using $8\delta_j\le a_j^{-1/128}$, the request
probability in a given state is at most
\begin{equation}\label{eq:thin}
 a_i^{-u}\prod_{l<f}a_{J(i,l)}^{-1/128}\le S^{-1-1/50}.
\end{equation}
For the second inequality take negative base-two logarithms.
The initial term $u d_i$ suffices throughout the first $H_0$
attempts since $u>(51/50)(v+1/64)c$. Each complete group at
destination $j$ adds $H_0 d_j/128>u(d_j-d_{j-1})$ by the two
parameter rows and large $M_*$. Hence each next group starts
with at least $u d_j$, proving the assertion by induction.
The request indicators at this state are iid over rows and independent
of the supply geometry and packet labels under the virtual law.

\subsection{Successful starts}
Use one slot per row. Give each state a separate category of
probability $p\in[b^2/S,4b^2/S]$ by prefix sampling. This is possible
because $v>2$ and $\sum b/\sqrt S$ tends to zero as $M_*$ increases,
by summing over the $H_0j$ states at destination $j$.
In each category subsequence put independent component starts with
dyadic probability comparable to $b^{-2}$ and independently thin them
to bundle starts at a fixed positive dyadic rate. At a bundle start
try the neutral construction on the first $h$ long chains and the
index test on the first $e$ auxiliary bits, rejecting if there are
too few positions or either test fails. Keep both values only on joint
success. They are independent uniforms given the labels since they
use separate bits.

Viewed from a bundle start the successive bundles have iid data.
Row lengths have uniform exponential tails at scale $S$, since bundle
starts on rows have iid probability comparable to $1/S$. Success has
probability bounded below uniformly. For instance require at least
$h$ components, each of the first $h$ of length at least $Cb^2$ in
the subsequence, then long chains and a full piece. The walk and
piece bounds of Section~\ref{sec:resources} apply, $h$ is constant,
and $e=O(\log S)\ll b^2$ permits the independent index test.

The interval from a successful start to just before the next one
is a grade-zero cell, with one spare packet at its start. These cells
are iid at a successful start. Indeed the successive successes group
iid trials into one success followed by failures. Their lengths $L_0$
satisfy $\E L_0\asymp S$ by the success intensity and have a uniform
exponential moment at scale $S$. For a bundle length $B$ choose
small $a>0$ so that $\E[e^{aB/S}\ind_{\rm failure}]<1-c'$ by
the uniform tail and success bounds. Sum the geometric series after
the initial successful trial, whose conditional exponential moment
is bounded. This allows dependence of success and length.

\subsection{One spare and a fixed batch}
Give each potential start an independent height. Define
\[
 \beta_0=1,\quad \beta_r=(513/512)2^{r-1}\ (r\ge1),\qquad
 N_r=2^{\lfloor\beta_r\log_2 S\rfloor},\quad
 m_r=\lceil25000\beta_r\rceil\quad(r\ge1).
\]
In particular $N_0=S$. At grade $r\ge1$ thin the preceding starts
by testing the remaining height at threshold $\log_2(N_r/N_{r-1})$,
calling a success raw. A raw start is retained if there is no further
raw start among the next $m_r$ lower starts. The new cell from a
retained start up to the next retained one has at least $m_r+1$
children. Keep the first child's spare as the new spare. Use the
next $m_r$ children's spares in order for still unfilled requests
in this cell in row order. Release every other spare permanently,
copying all unassigned packets. An earlier assignment stands.

\begin{lemma}[Cell lengths and demand]\label{lem:spare}
At a typical grade-$r$ start, lengths $L_r$ and remaining counts
$X_r$ have iid successive cell data. For integers $b'\ge1$,
\begin{align}
 \E L_r&\asymp N_r,\qquad
 \E L_r^{b'}\le C_{b'}^{r+1}N_r^{b'},\label{eq:lengths}\\
 \E S^{X_r/200}-1&\le S^{-100\beta_r}\qquad(r\ge1).
 \label{eq:sparewait}
\end{align}
All requests are filled almost surely.
\end{lemma}
\begin{proof}
Survival at each level depends on its threshold indicators and
the indicators at other starts, never on excess heights. Conditional
on those indicators the excesses at surviving starts are independent
fresh heights. Thus at grade $r$ the raw indicators are iid of
probability $\pi=N_{r-1}/N_r$ and independent of the preceding
cell contents and virtual requests.

In units of children the gaps between raw starts are iid geometric
of parameter $\pi$. Retention means that the outgoing gap exceeds
$m_r$. Thus the number $K_r$ of children comprises one long gap
and the subsequent short gaps before the next long one. This
regenerative decomposition gives iid successive cells and a count
independent of the sequence of child contents. Put
\[
 p_r=(1-\pi)^{m_r},\quad F(z)=\frac{\pi z}{1-(1-\pi)z},\qquad
 B(z)=\sum_{s=1}^{m_r}\pi(1-\pi)^{s-1}z^s .
\]
Conditioning the initial gap to be long and stopping at the next
long gap gives generating function $(F(z)-B(z))/(1-B(z))$.
Hence $\E K_r=1/(\pi p_r)$ and $\E e^{a\pi K_r}\le2$ for a small
absolute $a$. Indeed $F(e^{a\pi})\le 3/2$ for small $a$, and
$B(e^{a\pi})\le m_r\pi e^{a\pi m_r}$ is uniformly small.
The sum $\sum_{r\ge1}m_r\pi$ is uniformly small for large minimum
$S$, by $\pi\le2 S^{\beta_{r-1}-\beta_r}$ and doubling after
grade one. Thus $\prod_r p_r^{-1}$ is bounded. Multiply means
for the first estimate of \eqref{eq:lengths}. The second follows
by conditioning on $K_r$, using
$(\sum_{i\le K}x_i)^{b'}\le K^{b'-1}\sum_{i\le K}x_i^{b'}$
and the uniform moment bound on $\pi K_r$.

Write $\tau=1/200$, $M_r=\E S^{\tau X_r}-1$. At grade zero count
all requests. Conditional on $L_0$ their count is binomial with
parameter bounded by \eqref{eq:thin}, so
\[
 M_0\le \E\exp(S^{-3/200}L_0/S)-1\le C S^{-3/200}
\]
by the exponential moment. The count recursion is exact:
\[
 X_r=\left(\sum_{i=1}^{K_r}X_{r-1,i}-m_r\right)^+,\qquad
 M_r\le S^{-\tau m_r}\E(1+M_{r-1})^{K_r}.
\]
The last expectation is at most two since $M_{r-1}/\pi$ is small.
For $r=1$ this uses $1/512<3/200$ and thereafter the induction
bound \eqref{eq:sparewait} with $\beta_r=2\beta_{r-1}$.
Now $\tau m_r\ge125\beta_r$, which proves \eqref{eq:sparewait}.
By integrality and transport the unserved row density after grade
$r\ge1$ is at most $C N_r^{-100}$. It tends to zero.
\end{proof}

A spare cannot persist forever since that would require an unbounded
height. At each state assignments use only structural labels and
incoming indicators. Lemma~\ref{lem:spare} therefore justifies
Lemma~\ref{lem:trials} inductively in the order \eqref{eq:time}.
All claims hold simultaneously by countability. The sum of request
densities in \eqref{eq:thin} is finite, so every primary path ends
almost surely. The cylinder and payload proof of Section~\ref{sec:law}
applies, now without terminal partners.

\section{The cost of a spare}\label{sec:sparecost}
An assignment rule must also give a short read to a packet which is
never used. We give the geometric certificates first, then bound
the extra cost of discovering the incoming request lists.

\subsection{Certifying the nested cells}
A proposed grade-zero start is checked by reading its bundle through
the next delimiter. To certify an entire grade-$r$ cell from its
start, list its child starts through its right endpoint and verify
the raw and retention tests, recursively down to grade zero.
At grade $s$ the furthest test is for the right endpoint, looking
$m_s$ lower starts ahead. The next $s$-cell has at least $m_s+1$
children, so the last required child start still has a whole child
available there. Descend within that child to pay the next lookahead.
At the bottom allow one further cell to check success of the last
bundle. Thus the cell and at most two following cells suffice.
The checks at any proposed start use data only to its right, starting
at that position. One can bracket a specified row by enumerating
finite candidate decompositions in increasing windows and verifying
consecutive starts, including all failed tests between them. This
does not require a previously known starting point.

For the spare of an $r$-cell, inspect at most $m_{r+1}$ preceding
and following $r$-starts, with these end checks. If its start is
retained it stays a spare. Otherwise it enters the batch exactly
when a retained start lies within the preceding $m_{r+1}$ places.
These tests suffice since retention looks only forward. If neither
happens it is released. This decision uses no requests. Its expected
span from a typical $r$-start is $O((m_{r+1}+1)N_r)$ by
\eqref{eq:lengths} and the iid law on either side. For a packet
entering a grade-$r$ batch, $r\ge1$, the whole $r$-cell and its
incoming list determine whether and where it is used. All lower
assignments inside can be simulated from this decomposition.

\begin{lemma}[Earlier lists]\label{lem:earlier}
Let $t$ be large. Take an initial segment of groups in
\eqref{eq:time} whose states have $N_1\le t^{1-\zeta/4}$.
Except on an event of probability $O(t^{-20})$, the actual outcomes
and input records of requests in these groups in any interval
inside $[-t^2,t^2]$ can be determined with an added margin $o(t)$.
\end{lemma}
\begin{proof}
For each state take the greatest $r$ with $N_r\le t^{1-\zeta/4}$.
Then $r\ge1$ and $N_r\ge t^{(1-\zeta/4)/2}/2$ by the next doubling
of $\beta_r$ and rounding. By \eqref{eq:sparewait} and transport,
the probability of an actual request in $[-3t^2,3t^2]$ not served
by its chosen grade is $O(t^{-20})$ after a union over rows and
$O((1+\log\log t)^2)$ states.

For a fixed row the central $r$-cell has the start law biased by
$L_r/\E L_r$ and its neighbors have the ordinary start law. By
\eqref{eq:lengths} the probability that one of these finitely many
cells needed for a certificate exceeds $t^{1-\zeta/8}$ is at most
\[
 C_b^{r+2}(N_r/t^{1-\zeta/8})^b
\]
for each fixed positive integer $b$, using moment $b+1$ for the
central cell. Since $r=O(1+\log\log t)$ the prefactor is at most
a fixed power of $\log t$. Take $b>240/\zeta$ and sum over the
same rows, states and all needed grades. The bound is $O(t^{-20})$.

On the complementary event, start with an enlarged interval and
trim a constant times $t^{1-\zeta/8}$ per group. In each state
the incoming list there is determined by preceding outcomes at
the original rows, including promotions which skipped groups.
Read the chosen cells and simulate the assignments in them up
through the chosen grade, retaining the input live points and
promotion records. The total margin is $o(t)$ by the group count.
An unresolved request or missing boundary can result in failure.
Every successful read certifies the stated records, and on the
indicated event there is no failure. The estimates were simultaneous
over rows, so the target interval may itself be random.
\end{proof}

Consider a batch query centered at a specified row in a state and
grade $r\ge1$. For every $t\ge N_r$ the strictly earlier groups
have $N'_1\le t^{1-\zeta/4}$ by \eqref{eq:sep} and rounding, for
large minimum $S$. In dyadic budgets $N_r,2N_r,\ldots$ let $T_*$
be the first from which all the conclusions of
Lemma~\ref{lem:earlier} hold for those groups. A union bound on
subsequent failures gives
\begin{equation}\label{eq:excess}
 \E(T_*-N_r)\le C\sum_{l\ge0}(2^l N_r)^{-19}=O(N_r^{-19}).
\end{equation}
For geometric span $Z$ including the end checks, a dyadic budget
at least $\max(T_*,Z)$ suffices, as the required cell then fits
inside $[-t^2,t^2]$. Thus the read is bounded by $C(Z+T_*)$.
The read uses a finite certificate at the first successful budget.
Only the estimate uses $T_*$.
The excess in \eqref{eq:excess} can be charged at the specified
row once per state and grade without conditioning on membership.

\subsection{Cost of the location and assignment tests}
Put $\ell=\log S$ and $\Psi=\Psi_\varepsilon$. We can use a comparable
increasing majorant, since $\Psi$ is eventually increasing. The
denominator is increasing, so the cost of a constant times a sum of
distances is at most a constant times the sum of their costs.
For an event $E$, a nonnegative distance $Z$ and large $B$, splitting
at $B$ gives
\begin{equation}\label{eq:cost}
 \E[\Psi(Z)\ind_E]\le
 C_\varepsilon\frac{B\Prob(E)+\E[Z\ind_E]}
 {\log B\,(\log\log B)^{3+\varepsilon}} .
\end{equation}
We estimate the numerator at a fixed row by transporting from starts.
The means below include the indicator of the query.

\paragraph{First tests.}
In a given category stop the neutral search when the minimum test
excludes a change or the entire component is seen. Its joint survival
probability with membership at row distance $t\ge1$ is at most
\[
 C\min\{p,\ 1/t+1/S,\ p\exp(-c't/S)\}.
\]
Use \eqref{eq:twoends} with $p/b^2=O(1/S)$, and for the last
term use iid component starts of row probability comparable to
$1/S$ away from the queried position. Summing to $C'S\log S$ and
then using the exponential bound gives mean $O(\ell)$. Independently
of when this test stops, decide whether the auxiliary bit is among
the first $e$ positions of its bundle by examining at most $e$
preceding category positions. The restricted mean is $O(p e/p)
=O(\ell)$. Use \eqref{eq:cost} with $B=1/p$, observing that
$\log(1/p)\ge c'\ell$ since $v>2$.

\paragraph{Full bundles.}
After the component is read, at most two neutral sites per component
and at most $e$ auxiliary positions per bundle can need the full
bundle. At a bundle start the component count has bounded second
moment and the length has second moment $O(S^2)$. Multiplying by
start intensity $O(1/S)$ and using Cauchy--Schwarz gives candidate
probability $O((1+\ell)/S)$ and restricted mean span $O(1+\ell)$.
Use \eqref{eq:cost} at $B=S$. Once the bundle is read, rejection
or exclusion from the selected piece is known. At most $e+2h$
sites per usable packet still need an assignment test.

\paragraph{Spare membership.}
At each $r\ge0$ there is one spare per $r$-cell. Its candidate
positions are in the first bundle. By the membership test above
and transport, their intensity is $O((1+\ell)/N_r)$ and restricted
mean span is $O((1+\ell)(m_{r+1}+1))$. This includes the displacement
from a candidate to the start, bounded by the first cell length.
Use \eqref{eq:cost} at $B=N_r$, counting every successive decision
until release or batch entry.

\paragraph{Batch use.}
At $r\ge1$ exactly $m_r$ packets are offered per cell, so their
candidate intensity is $O((1+\ell)m_r/N_r)$. The restricted mean
for reading the whole cell and its bounded number of neighbors is
$O((1+\ell)m_r)$ by \eqref{eq:lengths}, since the maximum number
of candidates charged to a cell is deterministic. The earlier-list
read adds at most the same order plus $O(N_r^{-19})$ by
\eqref{eq:excess}, charging $N_r$ only on the query event.
Again take $B=N_r$ in \eqref{eq:cost}.

For destination $j$, $\ell\asymp c^j$, $\log N_r\asymp2^r\ell$
and $m_{r+1}=O(2^r)$. The preceding bounds give total cost per
state and grade $O_\varepsilon((1+j+r)^{-3-\varepsilon})$, including
the first two tests at $r=0$. The sum converges since there are
$H_0 j$ states at destination $j$ and $\sum_{j+r=n}j=O(n^2)$.

\subsection{Reading final values}
At a given primary row classify a nonempty path by its last state
and serving grade $r\ge1$ there. For a specified such pair the event
has probability at most $S^{-1-1/50}$ if $r=1$ by \eqref{eq:thin},
and at most $C N_{r-1}^{-100}$ otherwise by \eqref{eq:sparewait}
and transport. The terminal cell with its decomposition and the
earlier-list read determine the whole path, including the earlier
packets and the changed payload positions. This gives a finite
certificate without knowing the last state in advance. Search over
finite histories in increasing windows and accept only a fully
verified terminating one.

In fact the aggregate mean cost of these final reads is finite.
For a fixed last state and grade put $t_0=N_r^{1+1/200}$. Up to
$Ct_0$ charge this distance times the preceding event probability.
For $t\ge t_0$ the probability of this termination and failure to
read within $Ct$ is $O(t^{-20})$. Indeed the length-biased estimate
at the original row for the cell and neighbors gives
$C_b^{r+2}(N_r/t)^b$, which is $O(t^{-20})$ for large fixed $b$
since $N_r\le t^{200/201}$ and $r=O(1+\log\log t)$.
Lemma~\ref{lem:earlier} applies to all earlier groups. Thus the
additional integrated cost is $O(t_0^{-19})$.

A path has at most $C(1+j)^2(1+\log S)$ possible sites to charge
including its primary, since at most $O((1+j)^2)$ states precede
its last group and the index lengths are $O(1+\log S)$.
Transport the final read to each of these sites. The sum of the
bounds converges, since
\[
 (513/512)(1+1/200)<1+1/50,\qquad
 N_r\le2N_{r-1}^2\quad(r\ge2)
\]
and the logarithms of $S$ and $N_r$ grow geometrically in $j$ and
$r$, respectively. A used packet already located its primary in
the assignment test. Adding that primary read therefore gives
\eqref{eq:gauge} in row units and then in physical units. The
argument applies to either direction.

\subsection{A common subsequence for the two tails}
Use the second row of parameters. Now $d_j=2^jd_0$. Set
$t_j=\lceil2^{(22/5)d_j}\rceil$. The summed probability of categories
with destination $a>j$ is at most
$C\sum_{a>j}a2^{-(v-2)d_a}=o(1/t_j)$ since $2(v-2)=4.5>4.4$.
The aggregate final reads have finite mean, hence tail $o(1/t_j)$.
For $a\le j$ the preliminary component and bundle searches have scale
at most $2^{(v+1/64)d_j}$. In either direction from the queried slot
the delimiter indicators off that slot are iid of probability at
least $c/S$. The auxiliary test needs at most $O(d_j)$ category
positions of probability at least $c/S$. Thus the sum of these
tails at $t_j$ is $o(1/t_j)$ by the geometric and binomial bounds.

For membership and batch tests at grade $r\ge1$,
\[
 \log_2 N_r=(513/512)(v+g/(64H_0))d_{a+r-1}+O(2^r).
\]
The relative coefficient error from flooring $\log_2 S$ is at most
$1/d_a$ before multiplication, uniformly small for large $M_*$.
As $(513/512)(v+1/64)<4.30$ and $2(513/512)v>8$, either
$\log_2 N_r\le4.30 d_j$ or $\log_2 N_r\ge8d_j$ according as
$a+r-1\le j$ or $a+r-1>j$. At $r=0$ only the small case occurs.

For large cases sum the intensities
$C(1+\ell)(1+m_{r+1})/N_r$. For each $a\le j$ the first such
$r$ is $j-a+2$, with $2^r=O(d_j)$, and subsequent logarithms at
least double. The sum is $o(1/t_j)$ even with polynomial factors
in $d_j$. In small cases $r=O(1+j)$ and $m_{r+1}=O(d_j)$.
The queried candidate lies inside its own grade-zero cell, hence
in the relevant $r$-cell. Its geometric span is bounded by a sum
of $O(1+m_{r+1})$ neighboring cell lengths including the central
cell. The length-biased bound, or a union over these cells at
threshold $t_j/(C(1+m_{r+1}))$, gives at most
\[
 C_b^{r+2}(1+m_{r+1})^{b+2}(N_r/t_j)^b .
\]
Choose $b>100$ and sum over polynomially many small cases. The
factor $2^{-0.10 b d_j}$ makes this $o(1/t_j)$. At batch queries
apply Lemma~\ref{lem:earlier} at $t_j$ as well. All these tests
can use the same window centered at the queried site, so the
bounds control their maximum. One further window centered at a
located primary costs a constant factor. The combined row tail at
$Ct_j$ is $o(1/t_j)$, simultaneously for the two directions.
Physical conversion and rounding prove \eqref{eq:gaps} and finish
Theorem~\ref{thm:D}.

\section{Prescribed bases and products}\label{sec:extensions}

\begin{corollary}[Dyadic bases with a common auxiliary]\label{cor:dyadic}
Let $p,q$ be given finite positive bases all of whose probabilities
are inverse integral powers of two. Suppose their minimum information
lengths agree, their maximum lengths agree, and $M_j(p)=M_j(q)$ for
$0\le j\le3$. There exists a common finite Bernoulli base $c_*$
such that $\Bern(p\otimes c_*)$ and $\Bern(q\otimes c_*)$ admit
one finitary isomorphism satisfying \eqref{eq:gauge} in both directions.
\end{corollary}
\begin{proof}
Equal length laws give equal multiplicities, so in that case a
permutation suffices. Otherwise write the common extrema as $L,L+w$,
$w>0$. Adjoin a uniform $t\in\{0,\ldots,w\}$ with $t$ fair payload
bits and an additional $B$ independent fair bits. For an original
length $l$ use the rank $x=l-L+t-w$. Both laws $P_0,Q_0$ of this
rank have full support on $[-w,w]$ by the two endpoints. Take $B$
large enough that $M=(w+1)2^{L+B}$ clears the denominators of both
laws. At rank $x$ each literal atom has probability
$1/(M2^{w+x})$, so there are exactly $MP_0(x)2^{w+x}$ atoms on
the first side and similarly on the second. Thus a local relabeling
gives the required uniform sets and payloads of length $w+x$.

The moments of these ranks agree through three by independence.
After a monomial shift the difference polynomial is divisible over
the rationals by $(1-z)^4$, since its derivatives through three
vanish at 1. Use the first parameter row of Section~\ref{sec:unsigned}
with $k=4$, retaining the large design parameter $d_0$ and
$V_0=2^{u d_0}$ but using actual initial rank width $w$. The
estimate \eqref{eq:diff} now has a fixed factor given by the sum
of absolute coefficients of the quotient and no $\epsilon_0$.
Indeed the initial difference is a finite linear combination of
translates of a fourth difference. For $j\ge1$ its convolution gives
the same contrast bound on increasing $M_*$. The support comparison
still holds since $w$ is fixed.

Multiply all $\theta_f$ by a sufficiently small fixed positive
rational so $1-\alpha_\infty$ is below half the minimum density of
either initial law relative to $U_w$. At level zero use
\[
 P_{0,f}=\frac{P_0-(1-\alpha_f)U_w}{\alpha_f},\qquad
 Q_{0,f}=\frac{Q_0-(1-\alpha_f)U_w}{\alpha_f}.
\]
Then \eqref{eq:retry} is positive where $c<1$, the difference of
the two laws is $\Delta_0/\alpha_f$ and \eqref{eq:balance} is
unchanged. Their average need not be uniform. The counting part
of Lemma~\ref{lem:device} applies and the initial displacement is
trivially at most $2w$. All later states have the uniform average
in \eqref{eq:laws}. Enlarge the fixed $h$ to cover the initial
displacement plus the bound at the destination. The bit length
of $1/\epsilon_0$ is no longer needed, since the initial laws now
have fixed denominators. Taking $M_*$ large
absorbs the fixed factors in the reserve and index bounds.

It remains to process every original letter despite the thinning
by $1/V_0$. Adjoin a copied uniform color on $V_0$ colors and a
copied fair indicator. Use two families of rows, one for each
indicator value, with the preceding gaps of the other value.
For each family run one system per color, with separate resource
slots for every color on all rows of that family. Only rows of
the corresponding color are present as primaries in that system.
Thus each row participates as a primary exactly once and has the
required marginal presence probability in each system of its
family. Use disjoint copied structural bit fields for these finitely
many systems and attach the resource slots for the chosen family
at each site. These additions and the initial padding are a common
finite base independent of the original symbol. For each family
the Palm and sampling argument is exactly that of
Section~\ref{sec:resources}. Conditional on the copied structure
and colors, systems use disjoint independent points and bits.
Their conditional product laws therefore hold jointly, regardless
of dependence among the presence indicators. A finite sum of the
radius bounds proves the claim.
\end{proof}

\begin{corollary}[Countable and Markov examples]\label{cor:products}
Each finite example of Theorems~\ref{thm:A} and \ref{thm:D} yields
countably infinite iid examples with all information moments finite
and the same first discrepancy and radius laws. It also yields
finite irreducible aperiodic Markov examples with unequal transition
rows and the same radius laws, whose stationary transition-information
moments and log-pressure derivatives first differ at the same order.
\end{corollary}
\begin{proof}
Adjoin independently on each side the iid law $2^{-n-1}$ on
$n\ge0$ and copy it. The independent information sum has all moments
and its first unequal moment is preserved by the binomial formula.
A positive cylinder in the copied coordinate is independent of the
original decision, so the least radius is unchanged.

For the Markov assertion adjoin and copy the same independent stationary
chain with matrix and stationary vector
\[
 P=\begin{pmatrix}3/4&1/4\\1/3&2/3\end{pmatrix},
 \qquad \pi=(4/7,3/7).
\]
More generally any common finite irreducible aperiodic chain with
unequal rows works, using positive edges on its support. The transition
from $(a,i)$ to $(b,j)$ is $p_b P_{ij}$ or $q_b P_{ij}$. Stationary
one-step information is again a sum of independent informations.
The entrywise $t$-powered matrix on the support is a tensor product
with Perron root $P_p(t)\rho(P^{(t)})$ or $P_q(t)\rho(P^{(t)})$,
where $P^{(t)}$ powers positive entries and leaves zero entries zero.
The common term cancels in log pressure. Since $P_p(1)=P_q(1)=1$,
taking logarithms preserves the first differing derivative.
Equivalently, differences of block log moment generating functions
divided by block length cancel the common chain term exactly. This
calculation does not equate raw transition moments with asymptotic
cumulants for arbitrary chains. The same independent-cylinder
argument preserves the least radii.
\end{proof}

\section{Questions left open}
At order three Theorem~\ref{thm:C} excludes the denominator
$\log(2+R)$, while Theorem~\ref{thm:A} allows every power above 64
of that logarithm. What is the optimal slowly varying gauge?
At orders $k\ge4$ can the iterated logarithm in \eqref{eq:gauge}
be removed entirely? A vanishing lower limit in \eqref{eq:gaps}
does not settle this integral question.

For even $k\ge4$, can an equal-entropy finitary factor of finite
mean have first discrepancy $k$? Example~\ref{ex:even} explains
the limitation of pressure alone. Finally, which prescribed pairs
admit all subunit moments without a common auxiliary base? Unequal
variance already precludes this for general equal-entropy pairs.
Even at equal variance, the auxiliary resources in
Corollary~\ref{cor:dyadic} may be transformed by the code. Fixing
them to a realization need not leave an isomorphism of the original
processes.

\paragraph{Computational checks.}
The accompanying \texttt{verify\_certificates.py} checks finite
instances of the column bijections, assignments, ring identities
and parameter inequalities using exact arithmetic. The infinite
constructions and convergence arguments are proved above.

\paragraph{AI assistance.}
The author used generative AI tools to develop and check arguments,
draft the manuscript and prepare the verification code. The author
is responsible for the mathematical claims and the text.


\begingroup
\small
\begin{thebibliography}{99}

\bibitem{AS}
O. Angel and Y. Spinka,
Markov chains with exponential return times are finitary,
\arx{1908.06240} (2019).

\bibitem{Gabor24}
U. Gabor,
Moment-optimal finitary isomorphism for i.i.d.\ processes of equal entropy,
\arx{2412.15425} (2024).

\bibitem{Gabor25}
U. Gabor,
Moments of finitary factor maps between Bernoulli processes,
\arx{2509.06018} (2025).

\bibitem{GK}
C. Greene and D. J. Kleitman,
Strong versions of Sperner's theorem,
\emph{J. Combin. Theory Ser. A} \textbf{20} (1976), 80--88.
\doi{10.1016/0097-3165(76)90079-0}.

\bibitem{HHPR}
N. Harvey, A. E. Holroyd, Y. Peres and D. Romik,
Universal finitary codes with exponential tails,
\emph{Proc. Lond. Math. Soc.} (3) \textbf{94} (2007), 475--496.
Published online 12 December 2006. \doi{10.1112/plms/pdl018}.

\bibitem{HP}
N. Harvey and Y. Peres,
An invariant of finitary codes with finite expected square root coding length,
\emph{Ergodic Theory Dynam. Systems} \textbf{31} (2011), 77--90.
\doi{10.1017/S014338570900090X}. Preprint \arx{math/0309120v1},
submitted 8 September 2003.

\bibitem{KS}
M. Keane and M. Smorodinsky,
Bernoulli schemes of the same entropy are finitarily isomorphic,
\emph{Ann. of Math.} (2) \textbf{109} (1979), 397--406.
\doi{10.2307/1971117}.

\bibitem{MS}
T. Meyerovitch and Y. Spinka,
Entropy-efficient finitary codings, \arx{2201.06542} (2022).

\bibitem{Parry}
W. Parry, An information obstruction to finite expected coding length,
in \emph{Ergodic Theory} (Oberwolfach, 1978), Lecture Notes in Math.,
vol.~729, Springer, Berlin, 1979, pp.~163--168.
\doi{10.1007/BFb0063292}.

\bibitem{RS}
G. Ray and Y. Spinka,
Finitary codings for gradient models and a new graphical representation
for the six-vertex model, \arx{1908.09056v2} (2022).

\bibitem{Sch84}
K. Schmidt, Invariants for finitary isomorphisms with finite expected
code lengths, \emph{Invent. Math.} \textbf{76} (1984), 33--40.
\doi{10.1007/BF01388489}.

\bibitem{Sch87}
K. Schmidt, Hyperbolic structure preserving isomorphisms of Markov
shifts. II, \emph{Israel J. Math.} \textbf{58} (1987), 225--242.
\doi{10.1007/BF02785680}.

\bibitem{Serafin}
J. Serafin, The finitary coding of two Bernoulli schemes with unequal
entropies has finite expectation, \emph{Indag. Math. (N.S.)}
\textbf{7} (1996), 503--519. \doi{10.1016/S0019-3577(97)89136-7}.

\bibitem{Soo}
T. Soo, A monotone isomorphism theorem, \arx{1509.01669v2} (2016).

\bibitem{Spinka}
Y. Spinka, A new proof of finitary isomorphism for Markov chains,
\arx{2506.04069} (2025).

\end{thebibliography}
\endgroup
\end{document}